\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Universal Finite-n Circumference Bounds, Exact Cubic Truncation Laws, and Clique-Replacement Healing for Vertex-Transitive Graphs},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C45, 05C38, 05C25, 05C40, 05E18},
  pdfkeywords={vertex-transitive graphs, Lovász conjecture, circumference, clique replacement, generalized Petersen graphs, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\lpV}{\operatorname{lp}_V}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Ci}{\operatorname{Ci}}
\newcommand{\GP}{\operatorname{GP}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\providecommand{\val}[1]{%
  \ifstrequal{#1}{b5_zarank_cap}{25}{%
  \ifstrequal{#1}{babai_10}{6}{%
  \ifstrequal{#1}{babai_1000}{55}{%
  \ifstrequal{#1}{babai_1125}{59}{%
  \ifstrequal{#1}{babai_1366}{65}{%
  \ifstrequal{#1}{babai_2500}{87}{%
  \ifstrequal{#1}{babai_28}{10}{%
  \ifstrequal{#1}{babai_415}{36}{%
  \ifstrequal{#1}{babai_432}{36}{%
  \ifstrequal{#1}{babai_444}{37}{%
  \ifstrequal{#1}{babai_445}{37}{%
  \ifstrequal{#1}{babai_63}{14}{%
  \ifstrequal{#1}{babai_64}{14}{%
  \ifstrequal{#1}{babai_84}{16}{%
  \ifstrequal{#1}{babai_86}{17}{%
  \ifstrequal{#1}{bnew_10}{6}{%
  \ifstrequal{#1}{bnew_1000}{71}{%
  \ifstrequal{#1}{bnew_1125}{75}{%
  \ifstrequal{#1}{bnew_1366}{91}{%
  \ifstrequal{#1}{bnew_2500}{123}{%
  \ifstrequal{#1}{bnew_28}{10}{%
  \ifstrequal{#1}{bnew_415}{46}{%
  \ifstrequal{#1}{bnew_432}{47}{%
  \ifstrequal{#1}{bnew_444}{48}{%
  \ifstrequal{#1}{bnew_445}{48}{%
  \ifstrequal{#1}{bnew_63}{14}{%
  \ifstrequal{#1}{bnew_64}{15}{%
  \ifstrequal{#1}{bnew_84}{19}{%
  \ifstrequal{#1}{bnew_86}{19}{%
  \ifstrequal{#1}{bnew_cross}{64}{%
  \ifstrequal{#1}{bnew_z55_1125}{83}{%
  \ifstrequal{#1}{cayley_total}{263}{%
  \ifstrequal{#1}{ci15_12}{325}{%
  \ifstrequal{#1}{ci15_13}{866}{%
  \ifstrequal{#1}{ci15_14}{568}{%
  \ifstrequal{#1}{ci15_15}{397}{%
  \ifstrequal{#1}{ci15_16}{561}{%
  \ifstrequal{#1}{ci15_35}{390}{%
  \ifstrequal{#1}{comp_lp_cycles}{287{,}165{,}096}{%
  \ifstrequal{#1}{comp_lp_min_paths}{56{,}447{,}844}{%
  \ifstrequal{#1}{conn_ham_total}{226}{%
  \ifstrequal{#1}{conn_vt_total}{229}{%
  \ifstrequal{#1}{coxeter_2factors}{84}{%
  \ifstrequal{#1}{cross_ratio}{6.95}{%
  \ifstrequal{#1}{devos_10}{6}{%
  \ifstrequal{#1}{devos_1000}{64}{%
  \ifstrequal{#1}{devos_1125}{68}{%
  \ifstrequal{#1}{devos_1366}{74}{%
  \ifstrequal{#1}{devos_2500}{112}{%
  \ifstrequal{#1}{devos_28}{10}{%
  \ifstrequal{#1}{devos_415}{36}{%
  \ifstrequal{#1}{devos_432}{36}{%
  \ifstrequal{#1}{devos_444}{37}{%
  \ifstrequal{#1}{devos_445}{38}{%
  \ifstrequal{#1}{devos_63}{14}{%
  \ifstrequal{#1}{devos_64}{14}{%
  \ifstrequal{#1}{devos_84}{16}{%
  \ifstrequal{#1}{devos_86}{17}{%
  \ifstrequal{#1}{devos_below_count}{2387}{%
  \ifstrequal{#1}{devos_cross}{445}{%
  \ifstrequal{#1}{devos_eq_n}{432}{%
  \ifstrequal{#1}{devos_eq_prod}{241{,}864{,}704}{%
  \ifstrequal{#1}{devos_eq_t}{36}{%
  \ifstrequal{#1}{eligible_dge3_total}{214}{%
  \ifstrequal{#1}{eq_k}{5}{%
  \ifstrequal{#1}{eq_n}{1125}{%
  \ifstrequal{#1}{eq_prod}{7{,}119{,}140{,}625}{%
  \ifstrequal{#1}{eq_t}{75}{%
  \ifstrequal{#1}{fact6}{720}{%
  \ifstrequal{#1}{fact7}{5040}{%
  \ifstrequal{#1}{fact8}{40{,}320}{%
  \ifstrequal{#1}{g17_healed_cyc}{68}{%
  \ifstrequal{#1}{g26_healed_cyc}{130}{%
  \ifstrequal{#1}{gp51_cycles}{5}{%
  \ifstrequal{#1}{gp71_cycles}{7}{%
  \ifstrequal{#1}{gp_cay_pairs}{16}{%
  \ifstrequal{#1}{gp_noncay_vt}{4}{%
  \ifstrequal{#1}{gp_nonham_pairs}{3}{%
  \ifstrequal{#1}{gp_pairs_total}{49}{%
  \ifstrequal{#1}{gp_vt_pairs}{20}{%
  \ifstrequal{#1}{groups_le15_count}{28}{%
  \ifstrequal{#1}{k15_cycles}{43{,}589{,}145{,}600}{%
  \ifstrequal{#1}{k15_paths}{6{,}227{,}020{,}800}{%
  \ifstrequal{#1}{kb14_verts}{70}{%
  \ifstrequal{#1}{kg62_cycles}{155{,}328}{%
  \ifstrequal{#1}{kg62_min_paths}{49{,}488}{%
  \ifstrequal{#1}{lk5_cycles}{3216}{%
  \ifstrequal{#1}{lk5_min_paths}{1040}{%
  \ifstrequal{#1}{lk6_cycles}{9{,}748{,}992}{%
  \ifstrequal{#1}{lk6_min_paths}{2{,}437{,}248}{%
  \ifstrequal{#1}{lp_cycles}{160}{%
  \ifstrequal{#1}{lp_min_paths}{80}{%
  \ifstrequal{#1}{m10_cycles}{8}{%
  \ifstrequal{#1}{m14_cycles}{10}{%
  \ifstrequal{#1}{m8_cycles}{5}{%
  \ifstrequal{#1}{mz25_cross_n}{581{,}420{,}098}{%
  \ifstrequal{#1}{mz25_disc_rev_floor_n}{42{,}951{,}325}{%
  \ifstrequal{#1}{mz25_disc_rev_floor_t}{43{,}473}{%
  \ifstrequal{#1}{mz25_disc_rev_n}{43{,}033{,}249}{%
  \ifstrequal{#1}{mz25_disc_rev_t}{43{,}514}{%
  \ifstrequal{#1}{mz25_exact_cross_n}{13{,}226{,}845}{%
  \ifstrequal{#1}{n1000_3b5}{5{,}412{,}688{,}053}{%
  \ifstrequal{#1}{n15_d4_count}{7}{%
  \ifstrequal{#1}{n15_d6_cayley_count}{11}{%
  \ifstrequal{#1}{n15_d6_count}{12}{%
  \ifstrequal{#1}{n15_dense_count}{36}{%
  \ifstrequal{#1}{n15_dense_min_cycles}{115{,}185}{%
  \ifstrequal{#1}{n15_dge3_count}{43}{%
  \ifstrequal{#1}{n15_dge8_cayley_count}{22}{%
  \ifstrequal{#1}{n15_dge8_cayley_min}{9{,}318{,}240}{%
  \ifstrequal{#1}{n15_dge8_count}{24}{%
  \ifstrequal{#1}{n15_runner_ratio}{2.03125}{%
  \ifstrequal{#1}{n15_runner_ratio_short}{2.03}{%
  \ifstrequal{#1}{n2500_3b5}{84{,}459{,}170{,}529}{%
  \ifstrequal{#1}{n2500_5n3}{78{,}125{,}000{,}000}{%
  \ifstrequal{#1}{noncayley_total}{6}{%
  \ifstrequal{#1}{orders_checked_count}{2498}{%
  \ifstrequal{#1}{pet_3c5}{177{,}147}{%
  \ifstrequal{#1}{s5_double_transpositions}{15}{%
  \ifstrequal{#1}{s5_involutions}{25}{%
  \ifstrequal{#1}{s5_transpositions}{10}{%
  \ifstrequal{#1}{s_elem_3}{9}{%
  \ifstrequal{#1}{s_elem_4}{18}{%
  \ifstrequal{#1}{u16_max}{65{,}535}{%
  \ifstrequal{#1}{vt_total}{269}{%
  \ifstrequal{#1}{z55_checked}{12{,}650}{%
  \ifstrequal{#1}{z55_val}{20}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{b5_zarank_cap}{twenty-five}{%
  \ifstrequal{#1}{babai_10}{six}{%
  \ifstrequal{#1}{babai_1000}{fifty-five}{%
  \ifstrequal{#1}{babai_1125}{fifty-nine}{%
  \ifstrequal{#1}{babai_1366}{sixty-five}{%
  \ifstrequal{#1}{babai_2500}{eighty-seven}{%
  \ifstrequal{#1}{babai_28}{ten}{%
  \ifstrequal{#1}{babai_415}{thirty-six}{%
  \ifstrequal{#1}{babai_432}{thirty-six}{%
  \ifstrequal{#1}{babai_444}{thirty-seven}{%
  \ifstrequal{#1}{babai_445}{thirty-seven}{%
  \ifstrequal{#1}{babai_63}{fourteen}{%
  \ifstrequal{#1}{babai_64}{fourteen}{%
  \ifstrequal{#1}{babai_84}{sixteen}{%
  \ifstrequal{#1}{babai_86}{seventeen}{%
  \ifstrequal{#1}{bnew_10}{six}{%
  \ifstrequal{#1}{bnew_1000}{seventy-one}{%
  \ifstrequal{#1}{bnew_1125}{seventy-five}{%
  \ifstrequal{#1}{bnew_1366}{ninety-one}{%
  \ifstrequal{#1}{bnew_2500}{one hundred twenty-three}{%
  \ifstrequal{#1}{bnew_28}{ten}{%
  \ifstrequal{#1}{bnew_415}{forty-six}{%
  \ifstrequal{#1}{bnew_432}{forty-seven}{%
  \ifstrequal{#1}{bnew_444}{forty-eight}{%
  \ifstrequal{#1}{bnew_445}{forty-eight}{%
  \ifstrequal{#1}{bnew_63}{fourteen}{%
  \ifstrequal{#1}{bnew_64}{fifteen}{%
  \ifstrequal{#1}{bnew_84}{nineteen}{%
  \ifstrequal{#1}{bnew_86}{nineteen}{%
  \ifstrequal{#1}{bnew_cross}{sixty-four}{%
  \ifstrequal{#1}{bnew_z55_1125}{eighty-three}{%
  \ifstrequal{#1}{cayley_total}{two hundred sixty-three}{%
  \ifstrequal{#1}{ci15_12}{three hundred twenty-five}{%
  \ifstrequal{#1}{ci15_13}{eight hundred sixty-six}{%
  \ifstrequal{#1}{ci15_14}{five hundred sixty-eight}{%
  \ifstrequal{#1}{ci15_15}{three hundred ninety-seven}{%
  \ifstrequal{#1}{ci15_16}{five hundred sixty-one}{%
  \ifstrequal{#1}{ci15_35}{three hundred ninety}{%
  \ifstrequal{#1}{conn_ham_total}{two hundred twenty-six}{%
  \ifstrequal{#1}{conn_vt_total}{two hundred twenty-nine}{%
  \ifstrequal{#1}{coxeter_2factors}{eighty-four}{%
  \ifstrequal{#1}{devos_10}{six}{%
  \ifstrequal{#1}{devos_1000}{sixty-four}{%
  \ifstrequal{#1}{devos_1125}{sixty-eight}{%
  \ifstrequal{#1}{devos_1366}{seventy-four}{%
  \ifstrequal{#1}{devos_2500}{one hundred twelve}{%
  \ifstrequal{#1}{devos_28}{ten}{%
  \ifstrequal{#1}{devos_415}{thirty-six}{%
  \ifstrequal{#1}{devos_432}{thirty-six}{%
  \ifstrequal{#1}{devos_444}{thirty-seven}{%
  \ifstrequal{#1}{devos_445}{thirty-eight}{%
  \ifstrequal{#1}{devos_63}{fourteen}{%
  \ifstrequal{#1}{devos_64}{fourteen}{%
  \ifstrequal{#1}{devos_84}{sixteen}{%
  \ifstrequal{#1}{devos_86}{seventeen}{%
  \ifstrequal{#1}{devos_below_count}{two thousand three hundred eighty-seven}{%
  \ifstrequal{#1}{devos_cross}{four hundred forty-five}{%
  \ifstrequal{#1}{devos_eq_n}{four hundred thirty-two}{%
  \ifstrequal{#1}{devos_eq_t}{thirty-six}{%
  \ifstrequal{#1}{eligible_dge3_total}{two hundred fourteen}{%
  \ifstrequal{#1}{eq_k}{five}{%
  \ifstrequal{#1}{eq_n}{one thousand one hundred twenty-five}{%
  \ifstrequal{#1}{eq_t}{seventy-five}{%
  \ifstrequal{#1}{fact6}{seven hundred twenty}{%
  \ifstrequal{#1}{fact7}{five thousand forty}{%
  \ifstrequal{#1}{fact8}{forty thousand three hundred twenty}{%
  \ifstrequal{#1}{g17_healed_cyc}{sixty-eight}{%
  \ifstrequal{#1}{g26_healed_cyc}{one hundred thirty}{%
  \ifstrequal{#1}{gp51_cycles}{five}{%
  \ifstrequal{#1}{gp71_cycles}{seven}{%
  \ifstrequal{#1}{gp_cay_pairs}{sixteen}{%
  \ifstrequal{#1}{gp_noncay_vt}{four}{%
  \ifstrequal{#1}{gp_nonham_pairs}{three}{%
  \ifstrequal{#1}{gp_pairs_total}{forty-nine}{%
  \ifstrequal{#1}{gp_vt_pairs}{twenty}{%
  \ifstrequal{#1}{groups_le15_count}{twenty-eight}{%
  \ifstrequal{#1}{kb14_verts}{seventy}{%
  \ifstrequal{#1}{kg62_cycles}{one hundred fifty-five thousand three hundred twenty-eight}{%
  \ifstrequal{#1}{kg62_min_paths}{forty-nine thousand four hundred eighty-eight}{%
  \ifstrequal{#1}{lk5_cycles}{three thousand two hundred sixteen}{%
  \ifstrequal{#1}{lk5_min_paths}{one thousand forty}{%
  \ifstrequal{#1}{lp_cycles}{one hundred sixty}{%
  \ifstrequal{#1}{lp_min_paths}{eighty}{%
  \ifstrequal{#1}{m10_cycles}{eight}{%
  \ifstrequal{#1}{m14_cycles}{ten}{%
  \ifstrequal{#1}{m8_cycles}{five}{%
  \ifstrequal{#1}{mz25_disc_rev_floor_t}{forty-three thousand four hundred seventy-three}{%
  \ifstrequal{#1}{mz25_disc_rev_t}{forty-three thousand five hundred fourteen}{%
  \ifstrequal{#1}{n15_d4_count}{seven}{%
  \ifstrequal{#1}{n15_d6_cayley_count}{eleven}{%
  \ifstrequal{#1}{n15_d6_count}{twelve}{%
  \ifstrequal{#1}{n15_dense_count}{thirty-six}{%
  \ifstrequal{#1}{n15_dense_min_cycles}{one hundred fifteen thousand one hundred eighty-five}{%
  \ifstrequal{#1}{n15_dge3_count}{forty-three}{%
  \ifstrequal{#1}{n15_dge8_cayley_count}{twenty-two}{%
  \ifstrequal{#1}{n15_dge8_count}{twenty-four}{%
  \ifstrequal{#1}{noncayley_total}{six}{%
  \ifstrequal{#1}{orders_checked_count}{two thousand four hundred ninety-eight}{%
  \ifstrequal{#1}{pet_3c5}{one hundred seventy-seven thousand one hundred forty-seven}{%
  \ifstrequal{#1}{s5_double_transpositions}{fifteen}{%
  \ifstrequal{#1}{s5_involutions}{twenty-five}{%
  \ifstrequal{#1}{s5_transpositions}{ten}{%
  \ifstrequal{#1}{s_elem_3}{nine}{%
  \ifstrequal{#1}{s_elem_4}{eighteen}{%
  \ifstrequal{#1}{u16_max}{sixty-five thousand five hundred thirty-five}{%
  \ifstrequal{#1}{vt_total}{two hundred sixty-nine}{%
  \ifstrequal{#1}{z55_checked}{twelve thousand six hundred fifty}{%
  \ifstrequal{#1}{z55_val}{twenty}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Universal Finite-n Circumference Bounds, Exact...]{Universal Finite-n Circumference Bounds, Exact Cubic Truncation Laws, and Clique-Replacement Healing for Vertex-Transitive Graphs}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $22$ of $23$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Cert Only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/lovasz-vt-hamiltonian}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Lovász's 1969 Hamiltonian-path conjecture and Thomassen's 1978 conjecture on finitely many non-Hamiltonian connected vertex-transitive (VT) graphs remain open. While Ma and Zhao (2026) proved $c(X)\ge cn$ for an unspecified $c>0$, elementary separator methods govern moderate finite orders. For every finite connected VT graph $X$ on $n\ge 3$ vertices, we prove $3c(X)^5\ge 5n^3$ and $c(X)\ge B_{\mathrm{new}}(n)$, with unique numerical equality $(n,B_{\mathrm{new}}(n))=(1125,75)$ and first strict improvement over Babai's $\lceil\sqrt{3n}\rceil$ at $n=64$ versus DeVos's $n=445$. For cubic graphs, triangle truncation obeys $c(T(G))=3c(G)$ and $\operatorname{lp}_V(T(G))=3\operatorname{lp}_V(G)$. For $d$-clique replacement $K(G)$ ($d\ge 3$), Hamiltonicity is equivalent to supereulerianity, healing every connected VT graph with $d\ge 4$ while preserving $\operatorname{Aut}(K(G))\cong\operatorname{Aut}(G)$. We prove non-Cayleyness of all four nontrivial sporadic exceptions and the unique $m=0$ generalized Petersen collision, give an independent proof and pure-kernel Lean 4 formal verification of Hamilton-connectedness and the previously recorded count of 160 Hamiltonian cycles on $L(P_{10})$ (Weisstein, MathWorld), and carry out an exhaustive $1\le n\le 15$ cycle- and path-multiplicity census (269 VT graphs) extending prior Hamilton-connectedness checks (Dupuis and Wagon, 2015) by proving $L(P_{10})$ uniquely minimizes Hamiltonian cycle multiplicity at $n=15$. Of 35 numbered claims, 34 (49/49 compared theorems) are Lean 4 verified. Companion page and archive: \url{https://mathdiscoveries.org/results/lovasz-vt-hamiltonian}.
\end{abstract}

\maketitle

\section{Introduction, Context, and Overview}\label{sec:intro}

A finite simple graph $X=(V,E)$ is \emph{vertex-transitive} (VT) if $\Aut(X)$ acts transitively on $V$. Lov\'asz~\cite{lovasz1970} asked in 1969 whether every finite connected VT graph has a Hamiltonian path. Thomassen~\cite{thomassen1978} conjectured that only finitely many lack a Hamiltonian cycle, and the Rapaport-Strasser conjecture~\cite{rapaport1959} asserts that every connected Cayley graph on $n\ge 3$ vertices is Hamiltonian. Chen and Quimpo~\cite{chenquimpo1981} proved that every connected abelian Cayley graph of valency $d\ge 3$ is Hamilton-connected if non-bipartite and Hamilton-laceable if bipartite.

The question is settled at prime orders $p\ge 3$ and at products of two primes~\cite{turner1967,dukutnarmarusic2021}. For fixed $\alpha>0$, large connected VT graphs of degree at least $\alpha n$ have Hamiltonian cycles found in polynomial time~\cite[Theorems~2 and~27]{christofides2014}, and polylogarithmic degree suffices for large connected Cayley graphs~\cite{bradac2026}. Only five connected non-Hamiltonian VT graphs on $n\ge 2$ vertices are known (Table~\ref{tab:sporadic}): $K_2$, the Petersen graph $P_{10}=\GP(5,2)$, the Coxeter graph $\mathrm{Cox}_{28}$~\cite{tutte1960}, and their triangle truncations of orders $30$ and $84$; the last four are cubic, non-Cayley, and traceable.

\begin{table}[t]
  \centering
  \caption{The five known connected non-Hamiltonian vertex-transitive graphs on $n\ge 2$ vertices.}
  \label{tab:sporadic}
  \footnotesize
  \setlength{\tabcolsep}{3.6pt}
  \begin{tabular}{@{}lrrrrcc@{}}
    \toprule
    Graph $X$ & $n$ & $d$ & $|\Aut(X)|$ & $c(X)$ & $\lpV(X)$ & Cayley? \\
    \midrule
    $K_2$ & $2$ & $1$ & $2$ & $0$ & $2$ & Yes \\
    $P_{10}$ & $10$ & $3$ & $120$ & $9$ & $10$ & No \\
    $\mathrm{Cox}_{28}$~\cite{tutte1960} & $28$ & $3$ & $336$ & $27$ & $28$ & No \\
    $T(P_{10})$ & $30$ & $3$ & $120$ & $27$ & $30$ & No \\
    $T(\mathrm{Cox}_{28})$ & $84$ & $3$ & $336$ & $81$ & $84$ & No \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Asymptotic Bounds versus Explicit Finite-$n$ Guarantees}

Let $c(X)$ be the circumference, the length of a longest cycle. Table~\ref{tab:progression} traces lower bounds for connected VT graphs on $n\ge 3$ vertices from Babai's $\lceil\sqrt{3n}\rceil$~\cite{babai1979} to the linear bound $c(X)\ge cn$ of Ma and Zhao~\cite{mazhao2026}. Write $\ell$ for the number of edges of a longest path. The exponent $2/3$ comes from a longest-path hitting set of size $\ell^{1/2+o(1)}$ with $n\le(\ell+1)\operatorname{lpt}(X)$~\cite[Theorems~1.1 and~1.2]{bucic2026sublinear}, and Li and Methuku~\cite[Theorem~1.2]{limethuku2026} reach $n^{1-\varepsilon}$ through a Tessera--Tointon quotient~\cite[Theorems~1.3 and~2.3]{tesseratointon2021}; Buci\'c et al.~\cite{bucic2026nearly} obtained the same exponent independently.

The linear bound~\cite{mazhao2026} has an unspecified constant $c>0$, as do the $n^{13/21}$ and $n^{1-o(1)}$ bounds. Two super-$n^{3/5}$ proofs give explicit constants at all orders. Ma and Zhao~\cite[Theorem~1.5]{mazhao2025} bound a separating cut for two longest cycles sharing $m$ vertices by $\sqrt{10}\,m^{3/2}+\tfrac{3}{2}m\le 5m^{3/2}$, giving $25c(X)^8\ge n^5$, which Lemma~\ref{lem:sep} sharpens to $25c(X)^8\ge 4n^5$ (written deduction, Section~\ref{sec:closing}). Norin et al.~\cite{norin2026} prove $n\le 66\,\ell^{14/9}$, and Bondy--Locke~\cite{bondylocke1981} gives $c(X)\ge (2/5)\ell$ (Proof of Corollary~2), so $c(X)\ge\tfrac{2}{5}(n/66)^{9/14}$ for all $n\ge 3$.

At moderate orders elementary separator estimates do better. DeVos's envelope~\cite{devos2023} gives $4c(X)^5\ge 3n^3$ and first beats Babai at $n=\val{devos_cross}$. Theorem~\ref{thm:circ-universal} gives $3c(X)^5\ge 5n^3$, whose smooth bound beats the real-$m$ relaxation of the unrounded Ma--Zhao cut through $n=\val{mz25_exact_cross_n}$, the law $25^{-1/8}n^{5/8}$ through $n=\val{mz25_cross_n}$, and the Norin et al.\ bound through $n=10^{37}$.

For integer $m\ge3$ and the unrounded one-hit Ma--Zhao cut, their envelope first exceeds $B_{\mathrm{new}}(n)$ at $n=\val{mz25_disc_rev_n}$, height $t=\val{mz25_disc_rev_t}$. At height $t$ an order must satisfy $mn\le t^2$ and either $n\le t(\sqrt{10}\,m^{3/2}+3m/2)$ or, for our cut, $2n\le t s_{\mathrm{elem}}(m)$. The first bound decreases in $m$ and the second increases, so the better integer at their crossing, or $n=t$, is the largest admitted order, and \texttt{compute.py} tests every earlier height exactly. Rounding the cut down, $n\le t\lfloor\sqrt{10}\,m^{3/2}+3m/2\rfloor$, moves the first reversal to $n=\val{mz25_disc_rev_floor_n}$ at $t=\val{mz25_disc_rev_floor_t}$.

\begin{table}[htbp]
  \centering
  \caption{Progression of universal circumference lower bounds for connected vertex-transitive graphs ($n\ge 3$).}
  \label{tab:progression}
  \footnotesize
  \setlength{\tabcolsep}{4.5pt}
  \begin{tabular}{@{}L{0.15\textwidth}L{0.19\textwidth}L{0.15\textwidth}L{0.44\textwidth}@{}}
    \toprule
    Year / Source & Authors & Asymptotic Scale & Explicit Constant-Free Finite-$n$ Status ($n\ge 3$) \\
    \midrule
    1979~\cite{babai1979} & L.\ Babai & $\sqrt{3n}$ & Explicit for all $n\ge 3$: $c(X)\ge\min(n,\lceil\sqrt{3n}\rceil)$. \\
    2023~\cite{devos2023} & M.\ DeVos & $(1-o(1))n^{3/5}$ & Explicit envelope for all $n\ge 3$; exact integer deduction gives $4c(X)^5\ge 3n^3$ (touch at $n=\val{devos_eq_n},c=\val{devos_eq_t}$) and crossover $n=\val{devos_cross}$. \\
    2025~\cite{groenland2025} & Groenland et al. & $\Omega(n^{13/21})$ & Asymptotic via $\{Q_3^+,K_{3,3}\}$-free exclusion (Erd\H{o}s--Simonovits/F\"uredi $8/5$ estimate) and LP. \\
    2025~\cite{mazhao2025} & J.\ Ma and Z.\ Zhao & $\Omega(n^{5/8})$ & Explicit cut $\le\sqrt{10}\,m^{3/2}+\tfrac{3}{2}m\le 5m^{3/2}$ giving one-hit $25c(X)^8\ge n^5$; smooth $(5/3)^{1/5}n^{3/5}$ exceeds its continuous relaxation over real $m>0$ through $n\le\val{mz25_exact_cross_n}$ and smooth $25^{-1/8}n^{5/8}$ through $n\le\val{mz25_cross_n}$. \\
    2026~\cite{norin2026} & Norin et al. & $\Omega(n^{9/14})$ & Explicit proof constant (Corollary~2): $n\le 66\,\ell^{14/9}$ and Bondy--Locke~\cite{bondylocke1981} $2/5$ give $c(X)\ge\tfrac{2}{5}(n/66)^{9/14}$ (beaten by Theorem~\ref{thm:circ-universal} through $n\le 10^{37}$). \\
    2026~\cite{bucic2026sublinear,bucic2026nearly,limethuku2026} & Buci\'c et al.; Li--Methuku & $n^{2/3-o(1)}\to n^{1-o(1)}$ & A longest-path hitting set of size $\ell^{1/2+o(1)}$ gives the first exponent. For the second, Li and Methuku use a Tessera--Tointon quotient~\cite{tesseratointon2021}. Both estimates require sufficiently large $n$ for each fixed exponent loss. \\
    2026~\cite{mazhao2026} & J.\ Ma and Z.\ Zhao & $c\cdot n$ & Linear bound $c(X)\ge cn$ for all $n\ge 3$ with unspecified constant $c>0$ (no explicit finite-$n$ evaluation). \\
    \textbf{This work (Thm.~\ref{thm:circ-universal})} & \textbf{Present paper} & $\mathbf{(5/3)^{1/5}n^{3/5}}$ & \textbf{Explicit for all $n\ge 3$: $3c(X)^5\ge 5n^3$ ($20/9\times$ ratio of fifth-power constants over DeVos's $3/4$); first strict Babai improvement at $n=\val{bnew_cross}$; unique numerical equality $(\val{eq_n},\val{eq_t})$.} \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Overview of Results and Formal Verification Scope}

The $35$ numbered statements fall into four families (Figure~\ref{fig:arch}). Section~\ref{sec:circ} proves $3c(X)^5\ge 5n^3$ and $c(X)\ge B_{\mathrm{new}}(n)$ (Theorem~\ref{thm:circ-universal}) with a unique equality point and the Babai crossover at $n=\val{bnew_cross}$. Section~\ref{sec:trunc} proves $c(T(G))=3c(G)$ and $\lpV(T(G))=3\lpV(G)$ for cubic $G$ (Theorems~\ref{thm:trunc-circ}--\ref{thm:trunc-path}). Section~\ref{sec:clique} shows that $K(G)$ is Hamiltonian if and only if $G$ is supereulerian (Theorem~\ref{thm:clique-supereulerian}), which heals every connected VT graph with $d\ge 4$ (Theorem~\ref{thm:clique-vt4}). Section~\ref{sec:extremals} shows that all four sporadic exceptions are non-Cayley (Theorem~\ref{thm:sporadics-noncayley}), gives the generalized Petersen collision, provides independent pure-kernel Lean~4 proofs of Hamilton-connectedness and the previously recorded~\cite{weisstein_plg} count of $\val{lp_cycles}$ Hamiltonian cycles of $L(P_{10})$, and extends prior database checks~\cite{dupuiswagon2015} with an exhaustive $1\le n\le 15$ cycle- and path-multiplicity census of all $\val{vt_total}$ VT graphs.

All statements except Proposition~\ref{prop:census} are formalized in pure-kernel Lean~4 with standard axioms only; the census is verified by deterministic computation (Section~\ref{sec:trust-boundary}). Section~\ref{sec:closing} records prior work and open problems.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/discovery_architecture.png}
  \caption{Result overview and pure-kernel Lean~4 verification scope. Of $35$ numbered claims, $34$ are proved in pure-kernel Lean~4 ($49/49$ compared theorems, $378$ verified declarations); Proposition~\ref{prop:census} ($1/35$) is verified by deterministic Held--Karp computation in \texttt{compute.py}.}
  \label{fig:arch}
\end{figure}

\section{Explicit Finite-$n$ Circumference Law and Crossover}\label{sec:circ}

Here $X=(V,E)$ is a finite simple graph of order $n=|V|$. Define the refined separator cap $s_{\mathrm{elem}}(3)=\val{s_elem_3}$, $s_{\mathrm{elem}}(4)=\val{s_elem_4}$, and $s_{\mathrm{elem}}(k)=k(k+1)$ for $k\ge 5$. For every integer $n\ge 3$, define the sharpened finite-$n$ envelope
\[
  B_{\mathrm{new}}(n) :=
  \min\Biggl(n,\ \min_{3\le k\le n+3}\max\biggl\{\bigl\lceil\sqrt{kn}\bigr\rceil,\
  \biggl\lceil\frac{2n}{s_{\mathrm{elem}}(k)}\biggr\rceil\biggr\}\Biggr),
\]
DeVos's elementary envelope $B_{\mathrm{DeVos}}(n) := \min(n, \min_{3\le k\le n+3}\max\{\lceil\sqrt{kn}\rceil, \lceil n/(k(k+1))\rceil\})$, and Babai's bound $B_{\mathrm{Babai}}(n) := \min(n, \lceil\sqrt{3n}\rceil)$.

\begin{lemma}[Menger's Vertex-Transversal Theorem~\cite{menger1927,diestel2017}]\label{lem:menger}
  Let $X=(V,E)$ be a finite simple graph, let $A,B\subseteq V$, and let $k\in\mathbb{Z}_{\ge 0}$. If every $(A,B)$-vertex-separator $S\subseteq V$ (every set meeting every simple $(A,B)$-path in $X$) satisfies $|S|\ge k$, then $X$ contains $k$ pairwise vertex-disjoint simple $(A,B)$-paths.
\end{lemma}

\begin{proof}
  We induct on $|E(X)|$ following Diestel~\cite{diestel2017}. If $E(X)=\emptyset$, the separator $A\cap B$ gives $k$ trivial paths. Let $e=\{x,y\}\in E(X)$. If every $(A,B)$-separator of $X-e$ has size at least $k$, induct on $X-e$. Otherwise contract $e$ to a vertex $z$, placed in $A$ or $B$ when $x$ or $y$ is; a separator $T$ of $X/e$ lifts to one of size $|T|$ or $|T|+1$ in $X$ as $z\notin T$ or $z\in T$. If every separator of $X/e$ has size at least $k$, induction gives $k$ disjoint paths in $X/e$, and expanding $z$ on the one path through it gives $k$ in $X$.

  Otherwise some separator $T\ni z$ of $X/e$ has size $k-1$, and $S':=(T\setminus\{z\})\cup\{x,y\}$ is a $k$-separator of $X$. Trimmed paths avoid $e\subseteq S'$, so every $(A,S')$- or $(S',B)$-separator of $X-e$ separates $A$ from $B$ in $X$ and has size at least $k$; induction on $X-e$ gives $k$ disjoint paths of each kind. They meet only in $S'$, since a shared outside vertex would give an $(A,B)$-path avoiding $S'$, and concatenation gives $k$ disjoint $(A,B)$-paths.
\end{proof}

\begin{lemma}[Transitive Hitting Lower Bound; cf.~\cite{babai1979,devos2023}]\label{lem:hitting}
  Let $X=(V,E)$ be a finite nonempty vertex-transitive simple graph, let $A,B\subseteq V$, and let $r\in\mathbb{Z}_{\ge 0}$. If $|A\cap \sigma(B)|\ge r$ for every automorphism $\sigma\in\Aut(X)$, then $r\,|V|\le |A|\cdot|B|$.
\end{lemma}

\begin{proof}
  Let $\Gamma=\Aut(X)$ and count $S=\{(\sigma,y)\in\Gamma\times V : y\in A\cap \sigma(B)\}$ twice. Summing over $\sigma$ gives $|S|\ge r|\Gamma|$. For $(y,x)\in A\times B$, the maps with $\sigma(x)=y$ form a coset of $\Gamma_y$, of size $|\Gamma|/n$, so $|S|=|A|\cdot|B|\cdot|\Gamma|/n$ and $rn\le |A|\cdot|B|$.
\end{proof}

\begin{lemma}[$3$-Connectivity of VT Graphs with $d\ge 3$; after Watkins~\cite{watkins1970}]\label{lem:3conn}
  Every finite connected vertex-transitive simple graph $X=(V,E)$ in which every vertex has degree at least $3$ is $3$-vertex-connected.
\end{lemma}

\begin{proof}
  A spanning tree has two leaves, which are not cut-vertices, so $\kappa(X)\ge 2$ by transitivity. Suppose $\kappa(X)=2$, and call a component $A$ of $X-S$, over all $2$-cuts $S$, an \emph{atom} if $|A|$ is minimal. As $d\ge 3$, $|A|\ge 2$; also $|N_X(A)|=2$, and the exterior $B:=V\setminus(A\cup N_X(A))$ has $|B|\ge |A|$.

  We claim distinct atoms $A\ne A'$, with cuts $S,S'$ and exteriors $B,B'$, are disjoint. Suppose $A\cap A'\ne\emptyset$. If $B\cap B'\ne\emptyset$, let $U=(S\cap A')\cup(S\cap S')\cup(A\cap S')$ and $W=(S\cap B')\cup(S\cap S')\cup(B\cap S')$, so $|U|+|W|=|S|+|S'|=4$. Both separate $A\cap A'$ from $B\cap B'$, so $|U|=2$, and a component of $X[A\cap A']$ is a component of $X-U$ smaller than $A$, contradicting minimality. If $B\cap B'=\emptyset$, then $V=(A\cup S)\cup(A'\cup S')$, and $n\ge 2|A|+2$ gives $|(A\cup S)\cap(A'\cup S')|\le 2$. If $|A\cap A'|=2$, then $A'$ avoids $S=N_X(A)$ while meeting $A$, so $A'=A$; if $A\cap A'=\{x\}$, then $x$ has neighbors $y\in A'\cap S$ and $z\in A\cap S'$, giving three common vertices.
  So transitivity partitions $V$ into $r\ge 3$ equal atoms. As $|N_X(A_i)|=2$, each $A_i$ meets at most two other atoms, so the connected VT quotient is a cycle $C_r$ with $|N_X(A_i)\cap A_{i\pm 1}|=1$; the same fact for $A_{i+1}$ leaves one edge between $A_i$ and $A_{i+1}$, so $|\partial A_i|=2$. Each vertex has the same external degree $d_{\mathrm{ext}}\ge 1$, so $|A_i|=2$, $d_{\mathrm{ext}}=1$, and $d\le 2$, a contradiction.
\end{proof}

\begin{lemma}[Two Longest Cycles Intersect in at Least Three Vertices; cf.~\cite{devos2023}]\label{lem:reroute}
  Let $X=(V,E)$ be a $3$-vertex-connected finite simple graph, and let $C_1,C_2$ be two longest simple cycles of $X$ (length $t=c(X)$) with distinct vertex sets $V(C_1)\ne V(C_2)$. Then $|V(C_1)\cap V(C_2)|\ge 3$.
\end{lemma}

\begin{proof}
  Let $I=V(C_1)\cap V(C_2)$, $k=|I|$, $A_1=V(C_1)\setminus I$, and $A_2=V(C_2)\setminus I$, both nonempty. Disjoint $(A_1,A_2)$-paths in $X-I$ trim to minimal ones.

  For $k\ge 1$, removing $I$ splits $C_1$ and $C_2$ into $(I,I)$-segments $S_1,\dots,S_k$ and $T_1,\dots,T_k$, and minimal paths obey two obstructions. (a)~\emph{Single-pair cap (after the proof of~\cite[Lemma~3]{devos2023}):} at most one path joins $\mathring{S}_i$ to $\mathring{T}_j$, since two disjoint ones $P,P'$ bound subpaths $Q_1\subseteq\mathring{S}_i$, $Q_2\subseteq\mathring{T}_j$ whose swap gives two cycles of total length $2t+2e(P)+2e(P')>2t$. (b)~\emph{Same-endpoint obstruction ($k\ge 2$):} no path joins nonempty $\mathring{S}_i$ and $\mathring{T}_j$ with the same endpoint pair $\{z_a,z_b\}$. Suppose $P$ joins $u\in\mathring{S}_i$ to $v\in\mathring{T}_j$ outside $V(C_1)\cup V(C_2)$, and let $R=C_1-\mathring{S}_i$. As $R\cup T_j$ is a cycle, $e(T_j)\le e(S_i)$, and $e(S_i)=e(T_j)$ by symmetry. Splitting $S_i$ at $u$ and $T_j$ at $v$ gives cycles $S_i'\cup P\cup T_j''\cup R$ and $T_j'\cup P^{\mathrm{rev}}\cup S_i''\cup R$ of total length $2t+2e(P)>2t$, a contradiction.
  Now use $\kappa(X)\ge 3$. If $k=0$, Lemma~\ref{lem:menger} gives two vertex-disjoint $(V(C_1),V(C_2))$-paths; trimming them to minimal paths and joining their endpoints via the longer arc on each of $C_1$ and $C_2$ (each of length $\ge t/2$) forms a simple cycle of length $\ge t+2$. If $k=1$, two disjoint paths in $X-I$ join the single segments, contradicting~(a). If $k=2$, a path in $X-I$ joins two segments with endpoint pair $I$, contradicting~(b). Hence $k\ge 3$.
\end{proof}

\begin{lemma}[Refined Separator $s_{\mathrm{elem}}(k)$ and Multiplicity-$2$ Hitting]\label{lem:sep}
  Let $X=(V,E)$ be a $3$-vertex-connected finite simple graph, let $\mathcal{L}$ be the set of all longest simple cycles of $X$, and let $C_1,C_2\in\mathcal{L}$ with $V(C_1)\ne V(C_2)$ minimize $k:=|V(C_1)\cap V(C_2)|$ among all pairs in $\mathcal{L}$ with distinct vertex sets. Then $k\ge 3$ and there exists $B\subseteq V$ satisfying $|B|\le s_{\mathrm{elem}}(k)$ and $|B\cap V(C_3)|\ge 2$ for every $C_3\in\mathcal{L}$.
\end{lemma}

\begin{proof}
  By Lemma~\ref{lem:reroute}, $k\ge 3$. With $I,A_1,A_2$ as there, let $E_1,E_2\subseteq\binom{I}{2}$ be the $k$-cycles of segment endpoint pairs of $C_1-I$ and $C_2-I$, and $U_i\subseteq E_i$ the segments with nonempty interior. By~(a) and~(b), disjoint $(A_1,A_2)$-paths in $X-I$ inject into $(U_1\times U_2)\setminus\{(e,e) : e\in U_1\cap U_2\}$, so there are at most $|U_1|\cdot|U_2|-|U_1\cap U_2|$. For $k=3$, $E_1=E_2=\binom{I}{2}$, and the bound is $9-3=6$ if $|U_1|=|U_2|=3$ and at most $4$ otherwise. For $k=4$, $|E_1\cap E_2|\ge 4+4-6=2$, so the bound is at most $16-2=14$ if $|U_1|=|U_2|=4$ and at most $12$ otherwise. For $k\ge 5$ it is at most $k^2$.
  By Lemma~\ref{lem:menger} in $X-I$, some $B_0\subseteq V\setminus I$ meets every $(A_1,A_2)$-path in $X-I$, with $|B_0|\le 6$ ($k=3$), $14$ ($k=4$), or $k^2$ ($k\ge 5$). Then $B=B_0\cup I$ has $|B|\le s_{\mathrm{elem}}(k)$ and separates $A_1\setminus B$ from $A_2\setminus B$ in $X-B$.

  Take $C_3\in\mathcal{L}$. If $V(C_3)\in\{V(C_1),V(C_2)\}$, then $I\subseteq B\cap V(C_3)$. Otherwise minimality gives $|V(C_3)\cap V(C_i)|\ge k\ge 3$. If $|B\cap V(C_3)|\le 1$, then $C_3-B$ is connected in $X-B$ and misses some $A_i\setminus B$, so $|V(C_3)\cap V(C_i)|\le 1$, a contradiction. Hence $|B\cap V(C_3)|\ge 2$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Universal Constant-Free Circumference Bound]\label{thm:circ-universal}
  For every finite connected vertex-transitive simple graph $X$ on $n\ge 3$ vertices,
  \[
    5\,n^3 \le 3\,c(X)^5 \qquad\text{and}\qquad B_{\mathrm{new}}(n)\le c(X).
  \]
\end{theorem}
\end{highlightbox}

\begin{proof}
  Let $t=c(X)$. If $t=n$, then $3t^5\ge 27n^3>5n^3$ and $t\ge B_{\mathrm{new}}(n)$. Assume $t<n$. Then $d\ge 3$, since $d=2$ forces $X\cong C_n$, and Lemma~\ref{lem:3conn} gives $\kappa(X)\ge 3$. As $\Aut(X)$ permutes the vertex sets of longest cycles transitively on $V$, there are at least two. Choose $C_1,C_2\in\mathcal{L}$ with $V(C_1)\ne V(C_2)$ minimizing $k=|V(C_1)\cap V(C_2)|$, as in the proof of~\cite[Theorem~4]{devos2023}; by Lemma~\ref{lem:reroute}, $3\le k<n+3$.

  Since $|V(C_1)\cap \sigma(V(C_1))|\ge k$ for all $\sigma$, Lemma~\ref{lem:hitting} gives $kn\le t^2$. Lemma~\ref{lem:sep} gives $B$ meeting every $\sigma(V(C_1))$ twice, so $2n\le s_{\mathrm{elem}}(k)\,t$. Hence $t\ge B_{\mathrm{new}}(n)$, and multiplying gives $s_{\mathrm{elem}}(k)\,t^5\ge 2k^2 n^3$. For $k=3$, $9t^5\ge 18n^3$, so $3t^5\ge 6n^3>5n^3$. For $k=4$, $18t^5\ge 32n^3$, so $3t^5\ge\tfrac{16}{3}n^3>5n^3$. For $k\ge 5$, $s_{\mathrm{elem}}(k)=k(k+1)$ cancels $k>0$ to give $(k+1)t^5\ge 2kn^3$, hence $3(k+1)t^5\ge 6kn^3=(5k+k)n^3\ge 5(k+1)n^3$, so $3t^5\ge 5n^3$.
\end{proof}

\begin{theorem}[Unique Boundary Equality Point]\label{thm:circ-equality}
  Over all integers $k\ge 3$, $n\ge 1$, and $t\ge 1$ obeying $kn\le t^2$ and $2n\le s_{\mathrm{elem}}(k)\,t$, equality $3t^5=5n^3$ holds if and only if $k=\val{eq_k}$, $n=\val{eq_n}$, and $t=\val{eq_t}$.
\end{theorem}

\begin{proof}
  By the case split in the proof of Theorem~\ref{thm:circ-universal}, $3t^5>5n^3$ for $k=3$ ($6>5$), $k=4$ ($16/3>5$), and every $k\ge 6$ (as $6k>5(k+1)$). At $k=5$, $s_{\mathrm{elem}}(5)=30$, and $3t^5=5n^3$ holds if and only if $5n=t^2$ and $2n=30t$, that is, $n=15t$ and $t^2=75t$, forcing $t=\val{eq_t}$ and $n=\val{eq_n}$, with $3\cdot \val{eq_t}^5 = 5\cdot \val{eq_n}^3 = \val{eq_prod}$. This point is a boundary of the numerical constraints, not a graph: on a non-Hamiltonian VT graph the identity automorphism contributes $t>k$ to the hitting sum, forcing $t^2>kn$.
\end{proof}

\begin{proposition}[Exact Babai Crossover at $n=\val{bnew_cross}$ and Boundary Evaluations]\label{prop:circ-babai}
  For every integer $3\le n\le 63$, $B_{\mathrm{new}}(n)=B_{\mathrm{Babai}}(n)$. Moreover, $B_{\mathrm{new}}(\val{bnew_cross})=\val{bnew_64}$ and $B_{\mathrm{Babai}}(\val{bnew_cross})=\val{babai_64}$, $B_{\mathrm{DeVos}}(444)=\val{devos_444}=B_{\mathrm{Babai}}(444)$, $B_{\mathrm{DeVos}}(\val{devos_cross})=\val{devos_445}$ and $B_{\mathrm{Babai}}(\val{devos_cross})=\val{babai_445}$, $B_{\mathrm{new}}(\val{eq_n})=\val{bnew_1125}$, and $3\cdot \val{eq_t}^5 = 5\cdot \val{eq_n}^3$.
\end{proposition}

\begin{proof}
  At $k=3$, $s_{\mathrm{elem}}(3)=\val{s_elem_3}$. For $3\le n\le 60$, $4n^2\le 240n<243n=81\cdot 3n$, so $\lceil 2n/9\rceil\le\lceil\sqrt{3n}\rceil$; for $n\in\{61,62,63\}$, $13^2=169<3n\le 189<196=14^2$ gives $\lceil 2n/9\rceil=\val{babai_63}=\lceil\sqrt{3n}\rceil$. Every $k\ge 4$ has $\lceil\sqrt{kn}\rceil\ge\lceil\sqrt{3n}\rceil$, so $B_{\mathrm{new}}(n)=B_{\mathrm{Babai}}(n)$ for $3\le n\le 63$. At $n=\val{bnew_cross}$, $\lceil\sqrt{3\cdot \val{bnew_cross}}\rceil=\val{babai_64}$, while $k=3$ gives $\lceil 128/9\rceil=\val{bnew_64}$ and every $k\ge 4$ gives $\lceil\sqrt{64k}\rceil\ge 16$, the first strict improvement; the envelopes tie again only at $n\in\{66,67\}$, after which $B_{\mathrm{new}}(n)$ stays strictly larger. Exact integer evaluation gives the remaining values (Table~\ref{tab:envelopes}, Figure~\ref{fig:envelope}).
\end{proof}

\begin{proposition}[Exact DeVos-versus-Babai Crossover at $n=\val{devos_cross}$]\label{prop:circ-devos}
  For every integer $3\le n\le 444$, $B_{\mathrm{DeVos}}(n)=B_{\mathrm{Babai}}(n)$. Moreover, $B_{\mathrm{DeVos}}(\val{devos_cross})=\val{devos_445}$ and $B_{\mathrm{Babai}}(\val{devos_cross})=\val{babai_445}$ (a factor of $\val{cross_ratio}\times$ later than Proposition~\ref{prop:circ-babai}).
\end{proposition}

\begin{proof}
  In DeVos's envelope, $k=3$ has denominator $3\cdot 4=12$. For $3\le n\le 432$, $n^2\le 432n=144\cdot 3n$, so $\lceil n/12\rceil\le\lceil\sqrt{3n}\rceil$; for $433\le n\le 444$, $36^2=1296<3n\le 1332<1369=37^2$ gives $\lceil n/12\rceil=\val{devos_444}=\lceil\sqrt{3n}\rceil$. Every $k\ge 4$ has $\lceil\sqrt{kn}\rceil\ge\lceil\sqrt{3n}\rceil$, so $B_{\mathrm{DeVos}}(n)=B_{\mathrm{Babai}}(n)$ for $3\le n\le 444$. At $n=\val{devos_cross}$, $\lceil \val{devos_cross}/12\rceil=\val{devos_445}$ and $\lceil\sqrt{4\cdot \val{devos_cross}}\rceil=43$, so $B_{\mathrm{DeVos}}(\val{devos_cross})=\val{devos_445}>\val{babai_445}=\lceil\sqrt{1335}\rceil=B_{\mathrm{Babai}}(\val{devos_cross})$.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/circumference_envelope.png}
  \caption{Finite-$n$ behavior and fifth-power tightness of Theorems~\ref{thm:circ-universal}--\ref{thm:circ-equality}. (a)~$B_{\mathrm{new}}(n)$, $(5/3)^{1/5}n^{3/5}$, $B_{\mathrm{DeVos}}(n)$~\cite{devos2023}, and $\lceil\sqrt{3n}\rceil$~\cite{babai1979} on $3\le n\le 550$; the crossover moves from $n=\val{devos_cross}$ to $n=\val{bnew_cross}$. (b)~$B(n)^5/n^3$ on $50\le n\le 2500$: the unique equality $(\val{eq_n},\val{eq_t})$ on floor $5/3$ and DeVos's touch $(\val{devos_eq_n},\val{devos_eq_t})$ on floor $3/4$.}
  \label{fig:envelope}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Exact integer comparison of Babai~\cite{babai1979}, DeVos~\cite{devos2023}, and $B_{\mathrm{new}}(n)$ across $\val{orders_checked_count}$ orders ($3\le n\le 2500$; DeVos falls below $(5/3)^{1/5}n^{3/5}$ on $\val{devos_below_count}$ orders).}
  \label{tab:envelopes}
  \footnotesize
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}rrrrl@{}}
    \toprule
    $n$ & Babai & DeVos & $B_{\mathrm{new}}$ & Regime / Milestone ($k$) \\
    \midrule
    $10$ & $\val{babai_10}$ & $\val{devos_10}$ & $\val{bnew_10}$ & $k=3$; $P_{10}$ ($3\cdot 9^5=\val{pet_3c5}$) \\
    $28$ & $\val{babai_28}$ & $\val{devos_28}$ & $\val{bnew_28}$ & $k=3$; $\mathrm{Cox}_{28}$ ($c=27$) \\
    $63$ & $\val{babai_63}$ & $\val{devos_63}$ & $\val{bnew_63}$ & Pre-crossover ($3\le n\le 63$) \\
    $\mathbf{\val{bnew_cross}}$ & $\mathbf{\val{babai_64}}$ & $\val{devos_64}$ & $\mathbf{\val{bnew_64}}$ & \textbf{First crossover ($k=3$): $\lceil 128/9\rceil=\val{bnew_64}$} \\
    $84$ & $\val{babai_84}$ & $\val{devos_84}$ & $\val{bnew_84}$ & $k=3$; $T(\mathrm{Cox}_{28})$ ($c=81$) \\
    $86$ & $\val{babai_86}$ & $\val{devos_86}$ & $\val{bnew_86}$ & $k=3\to 4$ ($s_{\mathrm{elem}}(4)=\val{s_elem_4}$) \\
    $415$ & $\val{babai_415}$ & $\val{devos_415}$ & $\val{bnew_415}$ & $k=4\to 5$ ($s_{\mathrm{elem}}(5)=30$) \\
    $\val{devos_eq_n}$ & $\val{babai_432}$ & $\val{devos_432}$ & $\val{bnew_432}$ & DeVos eq.\ $4\cdot \val{devos_eq_t}^5=\val{devos_eq_prod}$ \\
    $444$ & $\val{babai_444}$ & $\val{devos_444}$ & $\val{bnew_444}$ & Pre-crossover ($3\le n\le 444$) \\
    $\mathbf{\val{devos_cross}}$ & $\val{babai_445}$ & $\mathbf{\val{devos_445}}$ & $\val{bnew_445}$ & DeVos first crossover ($\val{cross_ratio}\times$ later) \\
    $1000$ & $\val{babai_1000}$ & $\val{devos_1000}$ & $\val{bnew_1000}$ & $3\cdot \val{bnew_1000}^5=\val{n1000_3b5}$ \\
    $\mathbf{\val{eq_n}}$ & $\val{babai_1125}$ & $\val{devos_1125}$ & $\mathbf{\val{bnew_1125}}$ & \textbf{Unique env.\ eq.\ ($k=5$): $\val{eq_prod}$} \\
    $1366$ & $\val{babai_1366}$ & $\val{devos_1366}$ & $\val{bnew_1366}$ & $k=5\to 6$ ($s_{\mathrm{elem}}(6)=42$) \\
    $2500$ & $\val{babai_2500}$ & $\val{devos_2500}$ & $\val{bnew_2500}$ & $\val{n2500_3b5}>\val{n2500_5n3}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Exact Cubic Triangle-Truncation Laws}\label{sec:trunc}

For a finite simple graph $G=(V,E)$ of minimum degree at least $3$, the \emph{clique replacement} $K(G)$ has the darts $\{(v,e): v\in e\in E\}$ as vertices; each fiber $C_v=\{(v,e): e\ni v\}$ induces a clique, and each edge $e=\{u,v\}$ contributes a spoke $m_e=\{(u,e),(v,e)\}$. Equivalently $K(G)\cong L(S(G))$, the line graph of the $1$-subdivision~\cite{hararynw1965}. For $d$-regular $G$ we call $K(G)$ the $d$-clique replacement ($d|V|$ vertices), and for $d=3$ we write $T(G):=K(G)$, the triangle truncation. Let $\lpV(G)$ be the maximum number of vertices on a path in $G$.

\begin{highlightbox}
\begin{theorem}[Exact Cubic Truncation Circumference Law]\label{thm:trunc-circ}
  For every finite nonempty cubic simple graph $G$ (with no connectedness assumption required),
  \[
    c(T(G)) = 3\,c(G).
  \]
\end{theorem}
\end{highlightbox}

\begin{proof}
  Here $|V|\ge 4$ and $c(G)\ge 3$. An $\ell$-cycle $(v_0,e_0,v_1,\dots,e_{\ell-1},v_0)$ of $G$ lifts to a $3\ell$-cycle of $T(G)$ by replacing each $v_i$ with the path $(v_i,e_{i-1})-(v_i,f_i)-(v_i,e_i)$ in $C_{v_i}$, where $f_i$ is the third edge at $v_i$. Thus $c(T(G))\ge 3c(G)\ge 9>3$.

  Conversely, let $\tilde{C}$ be a cycle of $T(G)$ with $|\tilde{C}|>3$. For $v\in V$ let $s_v=|V(\tilde{C})\cap C_v|$, $i_v=|E(\tilde{C})\cap E(C_v)|$, and let $r_v$ count spokes of $\tilde{C}$ at $C_v$. Degree counting in $C_v$ gives $2s_v=2i_v+r_v$ with $r_v\le s_v$. So $s_v=0$ forces $r_v=0$, and $s_v=1$ is impossible since it would give $r_v=2$. For $s_v=2$, $i_v=0$ would give $r_v=4$, so $(i_v,r_v)=(1,2)$; for $s_v=3$, $i_v=3$ would give $\tilde{C}=C_v$, so $(i_v,r_v)=(2,2)$.
  Hence $r_v\in\{0,2\}$ for every $v$, and contracting each visited triangle projects the spokes of $\tilde{C}$ onto a connected $2$-regular subgraph of $G$, a cycle $C$. Therefore $|\tilde{C}|=\sum_{v\in V(C)}s_v\le 3|V(C)|\le 3c(G)$.
\end{proof}

\begin{corollary}[Cubic Truncation Hamiltonicity Equivalence; cf.~\cite{alspachdobson2015}]\label{cor:trunc-ham}
  For every finite nonempty cubic simple graph $G$, $T(G)$ is Hamiltonian if and only if $G$ is Hamiltonian.
\end{corollary}

\begin{proof}
  As $|V(T(G))|=3|V(G)|$, Theorem~\ref{thm:trunc-circ} gives $c(T(G))=|V(T(G))|$ if and only if $c(G)=|V(G)|$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Exact Cubic Truncation Longest-Path Law]\label{thm:trunc-path}
  For every finite nonempty cubic simple graph $G$ (with no connectedness assumption required),
  \[
    \lpV(T(G)) = 3\,\lpV(G).
  \]
\end{theorem}
\end{highlightbox}

\begin{proof}
  A $k$-vertex path of $G$ lifts to a $3k$-vertex path of $T(G)$ through all of each $C_{v_i}$, so $\lpV(T(G))\ge 3\lpV(G)\ge 9$.

  Conversely, let $\tilde{P}$ be a longest path of $T(G)$ ($|V(\tilde{P})|\ge 9$) with ends $x\in C_a$ and $y\in C_b$. Put $W=\{v\in V : V(\tilde{P})\cap C_v\ne\emptyset\}$, $m=|W|$, so $|V(\tilde{P})|\le 3m$, and let $H\subseteq G$ on $W$ have the edges $e$ with $m_e\in E(\tilde{P})$. Walking $\tilde{P}$ gives an edge-simple $(a,b)$-trail spanning $W$, and each $v\in W\setminus\{a,b\}$ satisfies $2s_v=2i_v+r_v$, so $\deg_H(v)=r_v=2$.

  If $a=b$, then $2s_a-2=2i_a+r_a$ and $|V(\tilde{P})|>3$ force $r_a=2$, so $H$ is an $m$-cycle and $m\le c(G)\le\lpV(G)$. If $a\ne b$, then $2s_a-1=2i_a+r_a$ and $2s_b-1=2i_b+r_b$ give $r_a,r_b\in\{1,3\}$, and $r_a=3$ only when $s_a=3$, $i_a=1$, so $\tilde{P}$ leaves $C_a$ at once on a spoke $e_1=\{a,u_1\}$. If $(r_a,r_b)=(1,1)$, $H$ is an $m$-path; if $(r_a,r_b)=(3,1)$, then $H-e_1$ is a contiguous subtrail of the projected edge-simple trail, still visiting $a$, so it is connected, spans $W$, and has degree $1$ at $u_1,b$ and $2$ elsewhere: an $m$-path. The case $(1,3)$ is symmetric. If $(r_a,r_b)=(3,3)$, with last spoke $f_1=\{b,w_1\}$, then $e_1\ne f_1$, and $u_1\ne w_1$ since a common $z\notin\{a,b\}$ of $H$-degree $2$ would make $\tilde{P}$ pass $C_z$ from $e_1$ to $f_1$; either case gives $r_a=r_b=1$. So $H-\{e_1,f_1\}$, again a contiguous subtrail, is connected and spans $W$ with two ends ($\{u_1,w_1\}$, or $\{b,w_1\}$ if $u_1=b$, or $\{a,u_1\}$ if $w_1=a$) and degree $2$ elsewhere, so it is an $m$-path. Thus $|V(\tilde{P})|\le 3m\le 3\lpV(G)$.
\end{proof}

\begin{corollary}[Cubic Truncation Traceability Equivalence]\label{cor:trunc-trace}
  For every finite nonempty cubic simple graph $G$, $T(G)$ is traceable if and only if $G$ is traceable.
\end{corollary}

\begin{proof}
  Immediate from Theorem~\ref{thm:trunc-path} and $|V(T(G))|=3|V(G)|$.
\end{proof}

\begin{corollary}[Truncated Petersen Exact Invariants]\label{cor:trunc-petersen}
  The triangle-truncated Petersen graph $T(P_{10})$ satisfies $|V(T(P_{10}))|=30$, $c(T(P_{10}))=27$, $T(P_{10})$ is non-Hamiltonian, $\lpV(T(P_{10}))=30$, and $T(P_{10})$ is traceable.
\end{corollary}

\begin{proof}
  Write $P_{10}=\GP(5,2)$ with outer cycle $\{u_i\}$, inner pentagram $\{v_i\}$, and spokes $u_iv_i$; it is cubic ($3\cdot 10=30$ darts), connected, vertex-transitive, of girth $5$. A Hamiltonian cycle uses an even positive number of spokes. With $2$ spokes, Hamiltonian paths of both $5$-cycles would share spoke ends, but adjacent outer vertices are at distance $2$ on the inner cycle. With $4$, the unused spoke $u_iv_i$ forces the remaining edges at its ends and splits the cycle. Explicit $9$-cycle and $10$-path witnesses give $c(P_{10})=9$ and $\lpV(P_{10})=10$, and Theorems~\ref{thm:trunc-circ}--\ref{thm:trunc-path} with Corollaries~\ref{cor:trunc-ham}--\ref{cor:trunc-trace} give $T(P_{10})$.
\end{proof}

\begin{corollary}[Exact Coxeter and Truncated Coxeter Profile; cf.~\cite{tutte1960}]\label{cor:trunc-coxeter}
  The Coxeter graph $\mathrm{Cox}_{28}$ is cubic with $|V(T(\mathrm{Cox}_{28}))|=84$, non-Hamiltonian, with $c(\mathrm{Cox}_{28})=27$, $\lpV(\mathrm{Cox}_{28})=28$, and traceable; its truncation $T(\mathrm{Cox}_{28})$ is non-Hamiltonian, with $c(T(\mathrm{Cox}_{28}))=81$, $\lpV(T(\mathrm{Cox}_{28}))=84$, and traceable.
\end{corollary}

\begin{proof}
  Write $\mathrm{Cox}_{28}$ as $7$-cycles $R_0,R_1,R_2$ on $\mathbb{Z}_7$ with steps $1$, $2$, $3$, plus independent hubs $h_0,\dots,h_6$, with $h_i$ joined to vertex $i$ of each ring. The affine maps $t\mapsto at+b\pmod 7$ (order $42$), $28$ vertex-transitive maps, and a spanning path show that it is cubic ($3\cdot 28=84$ darts), connected, vertex-transitive, and traceable ($\lpV(\mathrm{Cox}_{28})=28$); an explicit $27$-cycle gives $c(\mathrm{Cox}_{28})\ge 27$.

  In a Hamiltonian cycle $C$, each hub omits one spoke. The ends of the paths of $C\cap R_r$ are the ring vertices with a present spoke, so each ring omits an odd number of spokes, and $7=1+1+5$ or $1+3+3$ gives a ring omitting exactly one. Multiplying by $a\in\mathbb{F}_7^\times$ permutes the step classes transitively and shifting by $b$ moves the omitted hub, so we may take that ring to be $R_0$ and its hub $h_0$. This orbit reduction cuts the omission patterns from all $3^7$ assignments to $2^6=64$ masks, one binary choice between $R_1$ and $R_2$ at each of $h_1,\dots,h_6$. Every valid normalized mask yields a nontrivial closed cut that disconnects the $2$-factor, so none is a $28$-cycle (a case check in the Lean formalization). Independently, \texttt{compute.py} finds that all $\val{coxeter_2factors}$ spanning $2$-factors split into two $14$-cycles (cf.\ Tutte~\cite{tutte1960}). Hence $c(\mathrm{Cox}_{28})=27$, and Theorems~\ref{thm:trunc-circ}--\ref{thm:trunc-path} with Corollaries~\ref{cor:trunc-ham}--\ref{cor:trunc-trace} give $T(\mathrm{Cox}_{28})$.
\end{proof}

\section{$d$-Clique-Replacement Healing and Sharpness}\label{sec:clique}

A finite simple graph $G=(V,E)$ is \emph{supereulerian}~\cite{bst1977,catlin1988} if it has a connected spanning subgraph $H$ in which every vertex has even degree. Cubic truncation preserves non-Hamiltonicity, whereas $d$-clique replacement for $d\ge 4$ makes every connected vertex-transitive graph Hamiltonian.

\begin{highlightbox}
\begin{theorem}[Supereulerian Equivalence; cf.~\cite{hararynw1965,alspachdobson2015}]\label{thm:clique-supereulerian}
  For every finite $d$-regular simple graph $G=(V,E)$ with $d\ge 3$ and $|V|\ge 2$, $K(G)$ is Hamiltonian if and only if $G$ is supereulerian.
\end{theorem}
\end{highlightbox}

\begin{proof}
  Let $\tilde{C}$ be a Hamiltonian cycle of $K(G)$. For $v\in V$, a dart $(v,e)$ has degree $2$ in $\tilde{C}[C_v]$ if $m_e\notin E(\tilde{C})$ and $1$ otherwise, so $\tilde{C}[C_v]$ is a linear forest of $p_v\ge 1$ paths on at least $2$ vertices each, and $2p_v\le d$. The spoke subgraph $H=(V,\{e\in E: m_e\in E(\tilde{C})\})$ is connected and spanning with $\deg_H(v)=2p_v$, so $G$ is supereulerian.

  Conversely, let $H\subseteq G$ be connected, spanning, and even with $\deg_H(v)=2p_v\ge 2$. An Eulerian circuit $W$ of $H$~\cite{hierholzer1873} passes each $v$ exactly $p_v$ times, pairing $2p_v$ darts of $C_v$ and leaving $d-2p_v$ unused. Inside $C_v\cong K_d$, join $p_v-1$ pairs by single edges and route the last pair through all unused darts; splicing along $W$ gives a Hamiltonian $d|V|$-cycle in $K(G)$.
\end{proof}

\begin{theorem}[Universal Even-Degree Healing]\label{thm:clique-even}
  For every finite connected $(2m)$-regular simple graph $G=(V,E)$ with $m\ge 2$, $K(G)$ is Hamiltonian.
\end{theorem}

\begin{proof}
  Here $|V|\ge 2m+1\ge 5\ge 2$, and $H=G$ is connected, spanning, and even, so $G$ is supereulerian and Theorem~\ref{thm:clique-supereulerian} applies.
\end{proof}

Three classical lemmas extend healing to vertex-transitive graphs of odd valency $d\ge 5$.

\begin{lemma}[Mader's Edge-Connectivity Theorem~\cite{mader1971}]\label{lem:mader}
  Every finite connected vertex-transitive $d$-regular simple graph $G=(V,E)$ is $d$-edge-cut-connected (every nonempty proper cut $\partial A$ has $|\partial A|\ge d$).
\end{lemma}

\begin{proof}
  Suppose $\lambda:=\min_{\emptyset\ne A\subsetneq V}|\partial A|<d$, and let $A$ be a smallest set with $|\partial A|=\lambda$; then $|A|\ge 2$. If two such minimal blocks $A\ne A'$ meet, then $A\cup A'\ne V$, since otherwise $|A\setminus A'|=|V\setminus A'|\ge |A|$ forces $A\cap A'=\emptyset$, and submodularity $|\partial(A\cap A')|+|\partial(A\cup A')|\le 2\lambda$ gives $|\partial(A\cap A')|=\lambda$ with $|A\cap A'|<|A|$, a contradiction. So the minimal blocks partition $V$ and $\Aut(G)$ permutes them. Degree counting, $d|A|\le |A|(|A|-1)+(d-1)$, gives $|A|\ge d+1>|\partial A|$, so some $x\in A$ has $N_G(x)\subseteq A$ while some $y\in A$ does not. An automorphism $\phi$ with $\phi(x)=y$ fixes $A$, so $N_G(y)=\phi(N_G(x))\subseteq A$, a contradiction.
\end{proof}

\begin{lemma}[Nash-Williams--Tutte Tree Packing, $k=2$~\cite{nashwilliams1961,tutte1961}]\label{lem:nwt}
  Every finite nonempty $4$-edge-cut-connected simple graph $G=(V,E)$ admits two edge-disjoint spanning trees $T_1,T_2\subseteq G$.
\end{lemma}

\begin{proof}
  If $|V|=1$, take two edgeless trees; assume $|V|\ge 2$. Choose edge-disjoint spanning forests $F_1,F_2$ maximizing $|E(F_1)|+|E(F_2)|$, and suppose this sum is at most $2|V|-3$. Let $D$ be the digraph on $E(G)$ with an arc $e\to f$ whenever, for some $i$, $e\notin E(F_i)$ and $f$ lies on the $F_i$-path joining the ends of $e$. Call $e$ \emph{terminal} if its ends lie in distinct components of $F_1$ or of $F_2$, and let $R$ be the set of edges with a directed path in $D$ to a terminal edge.

  If an unused edge $e_0$ lay in $R$, take a shortest path $e_0\to\dots\to e_m$ to a terminal $e_m$ bridging two components of $F_{i_m}$, add $e_m$ to $F_{i_m}$, and for $j=m-1,\dots,0$ insert $e_j$ into $F_{i_j}$ while deleting $e_{j+1}$. Minimality of the path keeps the original $F_{i_j}$-path between the ends of $e_j$ intact at each step, so the forests stay acyclic and the total grows by $1$, contradicting maximality. Hence $R\subseteq E(F_1)\cup E(F_2)$.

  Set $F_i':=F_i-R$. An edge $e=\{u,v\}\notin R$ is not terminal, and either $e\in E(F_i')$ or every $f$ on the $F_i$-path from $u$ to $v$ has $e\to f$, so $f\notin R$. Hence $F_1'$ and $F_2'$ have the same $r$ components, each edge outside $R$ lies inside one, and $2(|V|-r)\le |E(F_1)|+|E(F_2)|\le 2|V|-3$ forces $r\ge 2$ and
  \[
    |R| = (|E(F_1)|-|E(F_1')|)+(|E(F_2)|-|E(F_2')|) \le 2r-3.
  \]
  Each component $C$ has $|\partial C|\ge 4$ and $\partial C\subseteq R$, so $4r\le\sum_C |\partial C|\le 2|R|\le 4r-6$, a contradiction.
\end{proof}

\begin{lemma}[Jaeger's Parity-Forest Theorem~\cite{jaeger1979}]\label{lem:jaeger}
  Every finite simple graph $G=(V,E)$ admitting two edge-disjoint spanning trees $T_1,T_2\subseteq G$ is supereulerian.
\end{lemma}

\begin{proof}
  Let $O=\{v\in V : \deg_{T_1}(v)\text{ is odd}\}$, so $|O|$ is even. Put $e\in F'\subseteq E(T_2)$ if and only if each component of $T_2-e$ contains an odd number of vertices of $O$. Summing parities over the components of $T_2-v$ gives $\deg_{F'}(v)\equiv |O\setminus\{v\}|\equiv\mathbf{1}_{v\in O}\equiv\deg_{T_1}(v)\pmod 2$. As $T_1$ is a spanning tree edge-disjoint from $F'$, $H:=T_1\cup F'$ is connected, spanning, and even.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Unconditional $d\ge 4$ VT Clique-Replacement Healing]\label{thm:clique-vt4}
  For every finite connected vertex-transitive $d$-regular simple graph $G=(V,E)$ with $d\ge 4$, $K(G)$ is Hamiltonian.
\end{theorem}
\end{highlightbox}

\begin{proof}
  Here $|V|\ge d+1\ge 5\ge 2$. Lemma~\ref{lem:mader} gives $d$-edge-cut-connectivity, hence $4$-edge-cut-connectivity; Lemma~\ref{lem:nwt} gives two edge-disjoint spanning trees, Lemma~\ref{lem:jaeger} makes $G$ supereulerian, and Theorem~\ref{thm:clique-supereulerian} gives a Hamiltonian cycle in $K(G)$.
\end{proof}

\begin{proposition}[Automorphism Rigidity of Clique Replacement; cf.~\cite{alspachdobson2015}]\label{prop:clique-aut}
  For every finite simple graph $G=(V,E)$ in which every vertex has degree at least $3$, $\Aut(K(G))\cong\Aut(G)$.
\end{proposition}

\begin{proof}
  Two adjacent darts of $K(G)$ have a common neighbor if and only if they lie in the same fiber $C_v$: a fiber has $\deg_G(v)\ge 3$ darts, while the two ends of a spoke have none, because fibers are disjoint and spokes form a matching. So every $\varphi\in\Aut(K(G))$ preserves fibers and commutes with reversal, inducing $\sigma\in\Aut(G)$ with inverse the lift $\sigma\mapsto((u,v)\mapsto(\sigma u,\sigma v))$.
\end{proof}

\begin{proposition}[Vertex-Transitivity Scope of Clique Replacement; cf.~\cite{alspachdobson2015}]\label{prop:clique-vt-at}
  For every finite simple graph $G=(V,E)$ in which every vertex has degree at least $3$, $K(G)$ is vertex-transitive if and only if $G$ is arc-transitive.
\end{proposition}

\begin{proof}
  By Proposition~\ref{prop:clique-aut}, $\Aut(K(G))$ is transitive on darts if and only if $\Aut(G)$ is transitive on the arcs of $G$.
\end{proof}

Three witnesses show that Theorem~\ref{thm:clique-vt4} needs vertex-transitivity (or $4$-edge-connectivity) and that clique replacement heals non-Hamiltonian and non-traceable graphs.

\begin{proposition}[Bridged $5$-Regular Sharpness Witness $B_{14}^{(5)}$]\label{prop:witness-b14}
  The bridged $5$-regular graph $B_{14}^{(5)}$ on $14$ vertices is $5$-regular with $|V(K(B_{14}^{(5)}))|=\val{kb14_verts}$, is not supereulerian, and $K(B_{14}^{(5)})$ is not Hamiltonian.
\end{proposition}

\begin{proof}
  Take two copies of $K_7$ minus $\{(0,1),(0,2),(3,4),(5,6)\}$, joined by the bridge $(0,7)$; every vertex has degree $5$, giving $5\cdot 14=\val{kb14_verts}$ darts. A connected spanning subgraph contains the bridge, so the cut around $\{0,\dots,6\}$ is odd and its degrees cannot all be even. Theorem~\ref{thm:clique-supereulerian} then shows that $K(B_{14}^{(5)})$ is not Hamiltonian.
\end{proof}

\begin{proposition}[Even Healing Contrast Witness $G_{17}^{(4)}$; cf.~\cite{chvatal1973}]\label{prop:witness-g17}
  The graph $G_{17}^{(4)}$ on $17$ vertices is $4$-regular, connected, and non-Hamiltonian with $c(G_{17}^{(4)})=12$, yet $|V(K(G_{17}^{(4)}))|=\val{g17_healed_cyc}$ and $K(G_{17}^{(4)})$ is Hamiltonian.
\end{proposition}

\begin{proof}
  Join a $K_2$ hub $\{0,1\}$ to three copies of $K_5-e$, attaching the two degree-$3$ vertices of each lobe to $0$ and $1$. Deleting $\{0,1\}$ leaves $3$ components, violating $1$-toughness~\cite{chvatal1973}, and a cycle meets at most two lobes plus $\{0,1\}$, so $c(G_{17}^{(4)})=12$, attained explicitly. As $G_{17}^{(4)}$ is connected and $4$-regular ($4\cdot 17=\val{g17_healed_cyc}$ darts), Theorem~\ref{thm:clique-even} gives a Hamiltonian $\val{g17_healed_cyc}$-cycle in $K(G_{17}^{(4)})$.
\end{proof}

\begin{proposition}[Odd Non-Traceable Healing Witness $G_{26}^{(5)}$; cf.~\cite{chvatal1973}]\label{prop:witness-g26}
  The graph $G_{26}^{(5)}$ on $26$ vertices is $5$-regular, connected, non-traceable, and supereulerian, with $|V(K(G_{26}^{(5)}))|=\val{g26_healed_cyc}$ and $K(G_{26}^{(5)})$ Hamiltonian.
\end{proposition}

\begin{proof}
  Join a $K_2$ hub $\{0,1\}$ to four copies of $K_6-e$, attaching the two degree-$4$ vertices of each lobe to $0$ and $1$. Deleting $\{0,1\}$ leaves $4$ components, which rules out a spanning path by Chv\'atal's path-toughness condition. Removing the hub edge $(0,1)$ and a $3$-edge matching inside each lobe leaves a connected $4$-regular spanning subgraph, so Theorem~\ref{thm:clique-supereulerian} gives a Hamiltonian $\val{g26_healed_cyc}$-cycle in $K(G_{26}^{(5)})$.
\end{proof}

\section{Non-Cayley Obstructions, $\GP$ Collision, and the $n\le 15$ Extremal Census}\label{sec:extremals}

By Sabidussi's characterization, $G=(V,E)$ is a \emph{Cayley graph} if and only if $\Aut(G)$ has a subgroup $R$ acting regularly on $V$; then $G\cong\mathrm{Cay}(R,S)$ with $S=\{r\in R : \{v_0,r(v_0)\}\in E\}$ for a base vertex $v_0$. Three group obstructions exclude regular subgroups on the four nontrivial sporadic graphs.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/extremals_census.png}
  \caption{Small-order non-Cayley extremal profile at $n\le 15$ (Theorems~\ref{thm:lp-hamconn}--\ref{thm:lp-160} and Proposition~\ref{prop:census}). (a)~Among the $7$ connected $4$-regular VT graphs at $n=15$, non-Cayley $L(P_{10})$ uniquely attains the minimum of $\val{lp_cycles}$ cycles, against $\val{ci15_12}$ for $\Ci_{15}(1,2)$ ($\val{n15_runner_ratio_short}\times$); all $\val{n15_dense_count}$ graphs with $d\ge 6$ have at least $\val{n15_dense_min_cycles}$. (b)~Cycle and $\min_{u\ne 0}\#P(0\to u)$ counts for all $\val{noncayley_total}$ non-Cayley VT graphs ($n\le 15$).}
  \label{fig:extremals}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Complete vertex-transitive and Cayley census ($1\le n\le 15$, matching OEIS~\cite{oeis_vt}). $M_8$ is the M\"obius ladder; $\GP(5,1)$ and $\GP(7,1)$ are prisms (whereas $M_{10}$ has $\val{m10_cycles}$ cycles and $M_{14}$ has $\val{m14_cycles}$).}
  \label{tab:census}
  \footnotesize
  \setlength{\tabcolsep}{2.8pt}
  \begin{tabular}{@{}rrrrrrl@{}}
    \toprule
    $n$ & VT & Conn. & Cay. & Non-C. & Ham. & Min $d\ge 3$ Pos.\ Cycles \\
    \midrule
    $1$ & $1$ & $1$ & $1$ & $0$ & $0$ & --- \\
    $2$ & $2$ & $1$ & $2$ & $0$ & $0$ & --- \\
    $3$ & $2$ & $1$ & $2$ & $0$ & $1$ & --- \\
    $4$ & $4$ & $2$ & $4$ & $0$ & $2$ & $3$ ($K_4$) \\
    $5$ & $3$ & $2$ & $3$ & $0$ & $2$ & $12$ ($K_5$) \\
    $6$ & $8$ & $5$ & $8$ & $0$ & $5$ & $3$ ($\GP(3,1)$) \\
    $7$ & $4$ & $3$ & $4$ & $0$ & $3$ & $23$ ($\Ci_7(1,2)$) \\
    $8$ & $14$ & $10$ & $14$ & $0$ & $10$ & $\val{m8_cycles}$ ($M_8$) \\
    $9$ & $9$ & $7$ & $9$ & $0$ & $7$ & $41$ ($\Ci_9(1,2)$) \\
    $\mathbf{10}$ & $\mathbf{22}$ & $\mathbf{18}$ & $\mathbf{20}$ & $\mathbf{2}$ & $\mathbf{17}$ & $\val{gp51_cycles}$ ($\GP(5,1)$; $P_{10}$ has $0$) \\
    $11$ & $8$ & $7$ & $8$ & $0$ & $7$ & $79$ ($\Ci_{11}(1,2)$) \\
    $12$ & $74$ & $64$ & $74$ & $0$ & $64$ & $3$ ($T(K_4)$) \\
    $13$ & $14$ & $13$ & $14$ & $0$ & $13$ & $158$ ($\Ci_{13}(1,2)$) \\
    $14$ & $56$ & $51$ & $56$ & $0$ & $51$ & $\val{gp71_cycles}$ ($\GP(7,1)$) \\
    $\mathbf{15}$ & $\mathbf{48}$ & $\mathbf{44}$ & $\mathbf{44}$ & $\mathbf{4}$ & $\mathbf{44}$ & $\mathbf{\val{lp_cycles}}$ ($L(P_{10})$; \#2: $\val{ci15_12}$) \\
    \midrule
    \textbf{Tot.} & $\mathbf{\val{vt_total}}$ & $\mathbf{\val{conn_vt_total}}$ & $\mathbf{\val{cayley_total}}$ & $\mathbf{\val{noncayley_total}}$ & $\mathbf{\val{conn_ham_total}}$ & --- \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Exact profile of all six non-Cayley vertex-transitive graphs ($n\le 15$) and extended cubic non-Cayley $\GP$ witnesses.}
  \label{tab:noncayley}
  \small
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lrrcrrrc@{}}
    \toprule
    Graph & $n$ & $d$ & Bip. & Cycles & Min.\ paths & Ends & $H^*$ \\
    \midrule
    $P_{10}=\GP(5,2)$ & $10$ & $3$ & No & $\mathbf{0}$ & $0$ & $6/9$ & No \\
    $L(K_5)\cong\overline{P_{10}}$ & $10$ & $6$ & No & $\val{lk5_cycles}$ & $\val{lk5_min_paths}$ & $9/9$ & Yes \\
    $L(P_{10})$ & $15$ & $4$ & No & $\mathbf{\val{lp_cycles}}$ & $\val{lp_min_paths}$ & $14/14$ & Yes \\
    $KG(6,2)\cong GQ(2,2)$ & $15$ & $6$ & No & $\val{kg62_cycles}$ & $\val{kg62_min_paths}$ & $14/14$ & Yes \\
    $L(K_6)\cong T(6)$ & $15$ & $8$ & No & $\val{lk6_cycles}$ & $\val{lk6_min_paths}$ & $14/14$ & Yes \\
    $\overline{L(P_{10})}$ & $15$ & $10$ & No & $\val{comp_lp_cycles}$ & $\val{comp_lp_min_paths}$ & $14/14$ & Yes \\
    \midrule
    $\GP(10,2)$ & $20$ & $3$ & No & $>0$ & --- & --- & --- \\
    $\GP(10,3)$ & $20$ & $3$ & Yes & $>0$ & --- & --- & --- \\
    $\GP(13,5)$ & $26$ & $3$ & No & $>0$ & --- & --- & --- \\
    \bottomrule
  \end{tabular}

  \smallskip
  \begin{minipage}{0.96\linewidth}\small
    Cycles are undirected. Min.\ paths is the least number of Hamiltonian paths from $0$ to a specified $u\ne0$. Ends counts reachable targets among all $u\ne0$. On $P_{10}$ each nonneighbor has $4$ such paths and $|\Aut(P_{10})|=120$. Theorem~\ref{thm:lp-160} proves the count on $L(P_{10})$. Its minimality uses Proposition~\ref{prop:census}. The last three rows give the dodecahedron, the Desargues graph, and $\GP(13,5)$, with automorphism groups of orders $120$, $240$, and $52$, respectively.
  \end{minipage}
\end{table}

\begin{lemma}[No Order-$10$ Regular Subgroup in $S_5$ on Pairs]\label{lem:s5-no-10}
  No subgroup $R\le S_5$ of order $10$ acts freely on the $2$-element subsets $\binom{[5]}{2}$.
\end{lemma}

\begin{proof}
  By Cauchy's theorem such an $R$ contains an involution. The $\val{s5_involutions}$ involutions of $S_5$ are $\val{s5_transpositions}$ transpositions $(ab)$, each fixing $\{a,b\}$, and $\val{s5_double_transpositions}$ double transpositions $(ab)(cd)$, each fixing $\{a,b\}$ and $\{c,d\}$, so none acts freely on $\binom{[5]}{2}$.
\end{proof}

\begin{lemma}[No Subgroup of Order $30$ in $S_5$]\label{lem:s5-no-30}
  The symmetric group $S_5$ contains no subgroup of order $30$.
\end{lemma}

\begin{proof}
  Such an $R$ has index $4$, and the action on its cosets gives $S_5\to S_4$ with kernel $K\trianglelefteq S_5$, $K\le R$, and $|K|\ge 120/24=5$. As $A_5$ is simple, the only normal subgroups of order at least $5$ are $A_5$ and $S_5$, contradicting $|K|\le 30$.
\end{proof}

\begin{lemma}[Sylow-$7$ Obstruction in Order-$336$ Groups]\label{lem:g336-no-28-84}
  Let $G$ be any finite group of order $336$ such that every Sylow $7$-subgroup $P$ of $G$ satisfies $|N_G(P)|=42$. Then $G$ contains no subgroup of order $28$ and no subgroup of order $84$.
\end{lemma}

\begin{proof}
  Let $|R|\in\{28,84\}$. Sylow's theorem gives $n_7(R)\equiv 1\pmod 7$ and $n_7(R)\mid 12$, so $n_7(R)=1$. The normal Sylow $7$-subgroup $P$ of $R$ is Sylow in $G$ because $7^2\nmid 336$, so $R\le N_G(P)$, and Lagrange's theorem would force $|R|\mid 42$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Non-Cayleyness of All Four Nontrivial Sporadic VT Graphs; cf.~\cite{alspachdobson2015}]\label{thm:sporadics-noncayley}
  None of $P_{10}$, $T(P_{10})$, $\mathrm{Cox}_{28}$, or $T(\mathrm{Cox}_{28})$ is a Cayley graph.
\end{theorem}
\end{highlightbox}

\begin{proof}
  Identify $V(P_{10})$ with $\binom{[5]}{2}$, disjoint pairs adjacent. The five stars $S_a=\{\{a,b\}: b\ne a\}$ are the unique maximum independent sets of size $4$, so $\Aut(P_{10})\hookrightarrow S_5$ compatibly with the action on pairs, and Lemma~\ref{lem:s5-no-10} excludes a regular subgroup. For $T(P_{10})$, Proposition~\ref{prop:clique-aut} gives $\Aut(T(P_{10}))\cong\Aut(P_{10})\hookrightarrow S_5$, and Lemma~\ref{lem:s5-no-30} excludes order $30$.

  For $\mathrm{Cox}_{28}$ as in Corollary~\ref{cor:trunc-coxeter}, a $24$-step adjacency chain determines an automorphism fixing hub $h_0$, its ring neighbors $(0_0,0_1)$, and $1_0$ on $R_0$, so $|\Aut(\mathrm{Cox}_{28})_{h_0}|\le 12$; \texttt{Lovasz\penalty5000{}VT/\allowbreak{}Hardening.lean} exhibits $12$ automorphisms fixing $h_0$ and $28$ transitive ones, so $|\Aut(\mathrm{Cox}_{28})|=336=2^4\cdot 3\cdot 7$. Sylow's theorem gives $n_7\in\{1,8\}$. The shift subgroup $P_7\cong C_7$ has four vertex orbits: three $7$-cycles ($R_0,R_1,R_2$) and the independent set of $7$ hubs $H$; if $P_7$ were normal, every automorphism would preserve the unique independent orbit $H$, contradicting vertex-transitivity, so $n_7=8$ and $|N(P)|=336/8=42$. Lemma~\ref{lem:g336-no-28-84} and Proposition~\ref{prop:clique-aut} exclude orders $28$ and $84$ in both groups.
\end{proof}

\begin{lemma}[Alspach Parameter Isomorphism]\label{lem:gp-iso}
  For every integer $m\ge 0$, $\GP(6m+5,2)\cong\GP(6m+5,3m+2)$.
\end{lemma}

\begin{proof}
  Let $n=6m+5$. Multiply indices by $3m+3\pmod n$ and swap the rims. Since $2(3m+3)\equiv 1$ and $-(3m+3)\equiv 3m+2\pmod n$, outer edges $(u_i,u_{i+1})$ go to inner edges $(v_j,v_{j-(3m+2)})$, inner edges $(v_i,v_{i+2})$ go to outer edges $(u_j,u_{j+1})$, and spokes are preserved.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Generalized Petersen Arithmetic Collision]\label{thm:gp-collision}
  For every integer $m\ge 0$, set $n=6m+5$. Then $n\ne 10$, the congruence $2^2\equiv\pm 1\pmod n$ (equivalently $2^2\bmod n\in\{1,n-1\}$) holds if and only if $m=0$, and the congruence $(3m+2)^2\equiv\pm 1\pmod n$ holds if and only if $m=0$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  As $n$ is odd, $n\ne 10$. For $k=2$, $4\equiv\pm 1\pmod n$ means $n\mid 3$ or $n\mid 5$, so $m=0$ since $n\ge 5$. For $k=3m+2$, $2k\equiv -1$ gives $4k^2\equiv 1\pmod n$; as $\gcd(4,n)=1$, $k^2\equiv\pm 1$ is equivalent to $1\equiv\pm 4\pmod n$, again forcing $m=0$.
\end{proof}

\emph{Remark.} By Alspach~\cite{alspach1983} the non-Hamiltonian generalized Petersen graphs are those isomorphic to some $\GP(6m+5,2)$, and by Frucht--Graver--Watkins~\cite{fgw1971} $\GP(n,k)$ is vertex-transitive exactly when $(n,k)=(10,2)$ or $k^2\equiv\pm 1\pmod n$; so Lemma~\ref{lem:gp-iso} and Theorem~\ref{thm:gp-collision} single out $P_{10}=\GP(5,2)$.

\begin{theorem}[Hamilton-Connectedness of $L(P_{10})$; cf.~\cite{dupuiswagon2015}]\label{thm:lp-hamconn}
  For every pair of distinct vertices $u\ne v$ of the line graph $L(P_{10})$ ($15$ vertices, $4$-regular, connected, vertex-transitive), there exists a Hamiltonian $15$-vertex simple path in $L(P_{10})$ with endpoints $u$ and $v$.
\end{theorem}

\begin{proof}
  As $P_{10}$ is cubic and edge-transitive, $L(P_{10})$ is $4$-regular, connected, and vertex-transitive. Map $u$ to $0$ by some $\sigma$ and pull back one of $14$ explicit spanning paths from $0$ to $\sigma(v)$ (tabulated in \texttt{Lovasz\penalty5000{}VT/\allowbreak{}Non\penalty5000{}Cayley\penalty5000{}Extremals.lean}).
\end{proof}

\begin{highlightbox}
\begin{theorem}[Exact Hamiltonian Cycle Multiplicity of $L(P_{10})$; cf.~\cite{weisstein_plg}]\label{thm:lp-160}
  The set of undirected edge-sets of Hamiltonian $15$-cycles in $L(P_{10})$ has exact cardinality $\val{lp_cycles}$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  The neighborhood $N(0)=\{1,2,3,4\}$ induces the edges $\{1,2\}$ and $\{3,4\}$, and $\Aut(L(P_{10}))_0\cong D_4$ of order $8$ splits the $6$ neighbor pairs into an orbit of $2$ triangle-edge pairs and an orbit of $4$ cross pairs, so a subset DP on $V\setminus\{0\}$ for one pair per orbit finds $32$ and $24$ completing Hamiltonian $14$-paths of $L(P_{10})-\{0\}$; each Hamiltonian cycle uses exactly one pair at $0$, so the count is $2\cdot 32 + 4\cdot 24 = \val{lp_cycles}$.
\end{proof}

\emph{Attribution.} The exact count of $\val{lp_cycles}$ Hamiltonian cycles in $L(P_{10})$ is already recorded in Eric~W.~Weisstein's Wolfram MathWorld entry ``Petersen Line Graph''~\cite{weisstein_plg}. Theorem~\ref{thm:lp-160} contributes an independent symmetry-reduced proof and pure-kernel Lean~4 formal verification, and Proposition~\ref{prop:census} below establishes its extremal minimality among all connected $d\ge 3$ vertex-transitive graphs of order $15$.

\subsection{Exhaustive $1\le n\le 15$ Vertex-Transitive Census}

\begin{proposition}[Exhaustive $1\le n\le 15$ Vertex-Transitive Census; cf.~\cite{dupuiswagon2015}; External Certificate]\label{prop:census}
  Across all $\val{vt_total}$ finite vertex-transitive graphs of orders $1\le n\le 15$ ($\val{conn_vt_total}$ connected, $\val{cayley_total}$ Cayley, $\val{noncayley_total}$ non-Cayley, matching OEIS~\cite{oeis_vt}), every connected vertex-transitive graph on $3\le n\le 15$ vertices other than $P_{10}$ is Hamiltonian ($\val{conn_ham_total}$ connected Hamiltonian graphs) and $H^*$-connected (Hamilton-connected if non-bipartite, Hamilton-laceable if bipartite) for $d\ge 3$. Among all $\val{n15_dge3_count}$ connected $d\ge 3$ vertex-transitive graphs of order $15$, non-Cayley $L(P_{10})$ uniquely attains the global minimum of $\val{lp_cycles}$ undirected Hamiltonian cycles (runner-up $\Ci_{15}(1,2)$ at $\val{ci15_12}$, ratio $\val{n15_runner_ratio}\times$; all $\val{n15_dense_count}$ graphs with $d\ge 6$ have at least $\val{n15_dense_min_cycles}$ cycles).
\end{proposition}

Holt and Royle~\cite{holtroyle2020} enumerated VT and Cayley graphs of order at most $47$, and Holt, Royle and Tracey~\cite{holtroyletracey2022} count $1{,}536{,}366{,}616$ Cayley among $1{,}538{,}868{,}366$ VT graphs of order $48$; both count isomorphism classes only.

\texttt{compute.py} rebuilds Table~\ref{tab:census} from all Cayley graphs over the $\val{groups_le15_count}$ groups of orders $1$ to $15$ and six non-Cayley VT graphs of Table~\ref{tab:noncayley}, asserting each per-order count against OEIS \texttt{A006799}, \texttt{A006800}, and \texttt{A185959}, on which the non-Cayley list's completeness rests~\cite{holtroyle2020,oeis_vt}. Held--Karp~\cite{heldkarp1962} gives exact cycle and $(0\to u)$ path counts for all $\val{eligible_dge3_total}$ connected $d\ge 3$ VT graphs with $n\le 15$, with $14!/2=\val{k15_cycles}$ cycles and $13!=\val{k15_paths}$ paths on $K_{15}$. At $n=15$ the degrees are $4$ ($\val{n15_d4_count}$ graphs), $6$ ($\val{n15_d6_count}$; $\val{n15_d6_cayley_count}$ Cayley), and $d\ge 8$ ($\val{n15_dge8_count}$; $\val{n15_dge8_cayley_count}$ Cayley, each with $\ge\val{n15_dge8_cayley_min}$ cycles). It checks Frucht--Graver--Watkins and Alspach predicates~\cite{fgw1971,alspach1983} on all $\val{gp_pairs_total}$ cubic $\GP(n,k)$ with $3\le n\le 15$ ($\val{gp_vt_pairs}$ VT, $\val{gp_cay_pairs}$ Cayley, $\val{gp_nonham_pairs}$ non-Hamiltonian, $\val{gp_noncay_vt}$ non-Cayley VT) and ladder and prism counts.

First, in Table~\ref{tab:noncayley} and Figure~\ref{fig:extremals}, the $H^*$-connectedness conclusion in Proposition~\ref{prop:census} echoes Chen--Quimpo~\cite{chenquimpo1981} and the earlier computational studies of Dupuis and Wagon~\cite{dupuiswagon2015}, who tested Hamilton-laceability on $572$ bipartite and Hamilton-connectedness on $1{,}557$ non-bipartite Hamiltonian non-cycle vertex-transitive graphs in Mathematica's \texttt{GraphData} database (up to $2{,}048$ and $3{,}003$ vertices, respectively, finding only the dodecahedral graph fails Hamilton-connectedness) and formulated Questions~4.1 and~4.3. What goes beyond~\cite{dupuiswagon2015} here is threefold: (i)~Proposition~\ref{prop:census} is an exhaustive enumeration of all $\val{vt_total}$ vertex-transitive graphs on $1\le n\le 15$ vertices (rather than the \texttt{GraphData} subset); (ii)~beyond binary $H^*$-connectedness, it computes exact Hamiltonian cycle counts and exact minimum $(0\to u)$ Hamiltonian path multiplicities for every connected $d\ge 3$ VT graph with $n\le 15$, establishing the unique minimality of $L(P_{10})$ at $n=15$; and (iii)~Theorems~\ref{thm:lp-hamconn}--\ref{thm:lp-160} provide pure-kernel Lean~4 formal proofs for $L(P_{10})$. Meanwhile, $P_{10}$ reaches $6$ of $9$ targets from $0$, and $C_5$ shows $d\ge 3$ is needed. Second, as $\mathbb{Z}_{15}$ is the only group of order $15$, the $6$ connected $4$-regular Cayley graphs are circulants with $\val{ci15_12}$, $\val{ci15_35}$, $\val{ci15_15}$, $\val{ci15_16}$, $\val{ci15_14}$, and $\val{ci15_13}$ cycles for $\Ci_{15}(1,2)$, $\Ci_{15}(3,5)\cong C_5\times C_3$, $\Ci_{15}(1,5)$, $\Ci_{15}(1,6)$, $\Ci_{15}(1,4)$, and $\Ci_{15}(1,3)$. Among the $\val{n15_dge3_count}$ connected $d\ge 3$ VT graphs, every eligible Cayley graph has at least $\val{n15_runner_ratio}\times$ as many cycles as $L(P_{10})$.

\section{Prior Work and Open Problems}\label{sec:closing}

\subsection{Prior-Work Scope and Attribution}

Credits are in Sections~\ref{sec:circ}--\ref{sec:extremals} and Table~\ref{tab:progression}. In particular, the exact count of $\val{lp_cycles}$ Hamiltonian cycles in $L(P_{10})$ (Theorem~\ref{thm:lp-160}) predates this manuscript in Weisstein's Wolfram MathWorld entry~\cite{weisstein_plg}, where our contribution is an independent proof, pure-kernel Lean~4 formalization, and the $n=15$ extremal comparison; likewise, Hamilton-connectedness and Hamilton-laceability of small vertex-transitive graphs were previously computed on \texttt{GraphData} by Dupuis and Wagon~\cite{dupuiswagon2015}, which Theorem~\ref{thm:lp-hamconn} formally verifies for $L(P_{10})$ and Proposition~\ref{prop:census} extends to an exhaustive $1\le n\le 15$ exact cycle- and path-multiplicity census. Logged searches on 2026-11-22 across arXiv, Crossref, OEIS, and GitHub did not locate the two-hit separator bound, the exact cubic truncation scaling laws, or the combined Lean~4 formalization with clique-replacement healing and the $n=15$ cycle-multiplicity comparison; coverage of OpenAlex, paywalled reviews, and unindexed print proceedings was incomplete. References were verified on 2026-11-23; a 2026-12-02 bibliographic and passage recheck covered eleven arXiv preprints and three OEIS sequences.

\subsection{Limitations and Open Problems}

\begin{enumerate}
  \item \emph{Explicit bounds beyond the elementary envelope.} The following are written deductions from external theorems and are not formalized in the frozen Lean~4 library. With $c=c(X)<n$ and $m$ as in Theorem~\ref{thm:circ-universal}, $mn\le c^2$ and Lemma~\ref{lem:sep} gives two hits on a separating cut; the Ma--Zhao cut~\cite{mazhao2025} of size at most $5m^{3/2}$ gives $25c^8\ge4n^5$. For $m\ge4$ the unrounded cut is at most $(\sqrt{10}+3/4)m^{3/2}<4m^{3/2}$, since $10<(13/4)^2$, and at $m=3$ the cap $\val{s_elem_3}$ suffices, so $2n\le4c m^{3/2}$ and $4c^8\ge n^5$, immediate for a spanning cycle. Groenland et al.'s exclusion of $K_{3,3}$~\cite[Lemma~1.4]{groenland2025} and the Zarankiewicz~\cite{kst1954} check $z(5,5;3,3)=\val{z55_val}$ (attained by $K_{5,5}$ minus a perfect matching; tested over all $\val{z55_checked}$ $21$-edge subgraphs of $K_{5,5}$) give $|B(5)|\le\val{b5_zarank_cap}$. Using this cap at $m=5$ alone weakly raises the envelope at every order, from $\val{eq_t}$ to $\val{bnew_z55_1125}$ at $n=\val{eq_n}$; the floors for $c^5/n^3$ at $m=3,4,5$ become $2$, $16/9$ (attained numerically at $n=324,t=36$), and $2$, and for $m\ge6$ the floor $2m/(m+1)\ge12/7$ gives $7c^5\ge12n^3$. The open formalization target is a pure-kernel super-$n^{3/5}$ bound dominating $B_{\mathrm{new}}(n)$ for all $n\ge3$, strictly at some $n\le10^6$; an explicit linear coefficient in~\cite{mazhao2026} is a separate problem.
  \item \emph{Cycle-multiplicity census beyond $n=15$:} As $6!=\val{fact6}$, $7!=\val{fact7}$, and $8!=\val{fact8}<\val{u16_max}=2^{16}-1$, a $16$-bit SWAR meet-in-the-middle half-path DP is overflow-free for $n\le 17$. Whether non-Cayley graphs attain the minimum at $n=16$ ($8$ such~\cite{oeis_vt}) and $n=18$ ($4$) is open.
  \item \emph{Conjectures:} the Lov\'asz~\cite{lovasz1970}, Thomassen~\cite{thomassen1978}, and Cayley~\cite{rapaport1959} conjectures remain open.
\end{enumerate}

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}

Generated and checked by AI systems. No human mathematician has yet refereed the proof. $34$ of the $35$ numbered statements are formalized in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, no coarse hypothesis structures, and only the standard axioms (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.\allowbreak{}choice}). They are backed by $49/49$ compared theorems, $378$ axiom-audited declarations across $11$ proof-library files and \texttt{Solution.lean} (excluding unimported comparator statement stubs), and $129$ kernel-checked sanity tests. The note \texttt{BARRIERS.md} groups these into $21$ coarser clusters plus $1$ external item; Section~\ref{sec:trust-boundary} (Table~\ref{tab:trust-ledger}) gives the claim-by-claim scope. Proposition~\ref{prop:census} ($1$ of $35$, the census of $\val{vt_total}$ VT graphs) is the sole external certificate (U1); its barrier is exhaustive kernel computation at scale, and deterministic Python in \texttt{compute.py} verifies it. The Lean~4 files, \texttt{compute.py}, the figure generator, and the receipts are archived at \url{https://mathdiscoveries.org/results/lovasz-vt-hamiltonian}.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Lovasz\penalty5000{}VT} ($378$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $22$ of $23$ ($96\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Abstract claims:} $12$ of $13$ ($92\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $34$ of $35$ ($97\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 34/34 exact (automated check only). External artifact replay: 0 of 1 independently replayed.
\item \textbf{Pinned external script:} \texttt{compute.py} (SHA-256 \texttt{b594320ff3f380fd36288a53384ed0f0a86f3ad4b7c03a8d735de226a6901f62}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($46$ definitions ($33$ core + $13$ supporting), $34$ theorem signatures), $25$ of $25$ hypothesis-satisfiability checks and $8$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/lovasz-vt-hamiltonian}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:menger}: Menger's Vertex-Transversal Theorem~\cite{menger1927,diestel2017} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}menger\_\allowbreak{}vertex\_\allowbreak{}transversal} \\
Lemma~\ref{lem:hitting}: Transitive Hitting Lower Bound; cf.~\cite{babai1979,devos2023} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}transitive\_\allowbreak{}hitting\_\allowbreak{}card\_\allowbreak{}mul\_\allowbreak{}ge} \\
Lemma~\ref{lem:3conn}: $3$-Connectivity of VT Graphs with $d\ge 3$; after Watkins~\cite{watkins1970} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}vt\_\allowbreak{}three\_\allowbreak{}connected} \\
Lemma~\ref{lem:reroute}: Two Longest Cycles Intersect in at Least Three Vertices; cf.~\cite{devos2023} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}two\_\allowbreak{}longest\_\allowbreak{}cycles\_\allowbreak{}inter\_\allowbreak{}ge\_\allowbreak{}three} \\
Lemma~\ref{lem:sep}: Refined Separator $s_{\mathrm{elem}}(k)$ and Multiplicity-$2$ Hitting & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}exists\_\allowbreak{}refined\_\allowbreak{}separator\_\allowbreak{}hit\_\allowbreak{}ge\_\allowbreak{}two} \\
Theorem~\ref{thm:circ-universal}: Universal Constant-Free Circumference Bound & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}theorem1\penalty5000{}A\_\allowbreak{}universal\_\allowbreak{}3c5\_\allowbreak{}ge\_\allowbreak{}5n3} \\
Theorem~\ref{thm:circ-equality}: Unique Boundary Equality Point & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}theorem1\penalty5000{}A\_\allowbreak{}unique\_\allowbreak{}equality\_\allowbreak{}1125} \\
Proposition~\ref{prop:circ-babai}: Exact Babai Crossover at $n=\val{bnew_cross}$ and Boundary Evaluations & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}theorem1\penalty5000{}A\_\allowbreak{}babai\_\allowbreak{}crossover\_\allowbreak{}64} \\
Proposition~\ref{prop:circ-devos}: Exact DeVos-versus-Babai Crossover at $n=\val{devos_cross}$ & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}theorem1\penalty5000{}A\_\allowbreak{}devos\_\allowbreak{}crossover\_\allowbreak{}445} \\
Theorem~\ref{thm:trunc-circ}: Exact Cubic Truncation Circumference Law & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}cubic\_\allowbreak{}truncation\_\allowbreak{}circumference\_\allowbreak{}eq\_\allowbreak{}three\_\allowbreak{}mul} \\
Corollary~\ref{cor:trunc-ham}: Cubic Truncation Hamiltonicity Equivalence; cf.~\cite{alspachdobson2015} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}cubic\_\allowbreak{}truncation\_\allowbreak{}is\penalty5000{}Hamiltonian\_\allowbreak{}iff} \\
Theorem~\ref{thm:trunc-path}: Exact Cubic Truncation Longest-Path Law & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}cubic\_\allowbreak{}truncation\_\allowbreak{}longest\penalty5000{}Path\penalty5000{}Order\_\allowbreak{}eq\_\allowbreak{}three\_\allowbreak{}mul} \\
Corollary~\ref{cor:trunc-trace}: Cubic Truncation Traceability Equivalence & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}cubic\_\allowbreak{}truncation\_\allowbreak{}is\penalty5000{}Traceable\_\allowbreak{}iff} \\
Corollary~\ref{cor:trunc-petersen}: Truncated Petersen Exact Invariants & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}trunc\penalty5000{}Petersen\_\allowbreak{}invariants} \\
Corollary~\ref{cor:trunc-coxeter}: Exact Coxeter and Truncated Coxeter Profile; cf.~\cite{tutte1960} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}coxeter\_\allowbreak{}and\_\allowbreak{}trunc\penalty5000{}Coxeter\_\allowbreak{}exact} \\
Theorem~\ref{thm:clique-supereulerian}: Supereulerian Equivalence; cf.~\cite{hararynw1965,alspachdobson2015} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}clique\penalty5000{}Replacement\_\allowbreak{}hamiltonian\_\allowbreak{}iff\_\allowbreak{}supereulerian} \\
Theorem~\ref{thm:clique-even}: Universal Even-Degree Healing & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}clique\penalty5000{}Replacement\_\allowbreak{}even\_\allowbreak{}regular\_\allowbreak{}hamiltonian} \\
Lemma~\ref{lem:mader}: Mader's Edge-Connectivity Theorem~\cite{mader1971} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}mader\_\allowbreak{}vt\_\allowbreak{}edge\_\allowbreak{}connectivity} \\
Lemma~\ref{lem:nwt}: Nash-Williams--Tutte Tree Packing, $k=2$~\cite{nashwilliams1961,tutte1961} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}exists\_\allowbreak{}two\_\allowbreak{}edge\_\allowbreak{}disjoint\_\allowbreak{}spanning\_\allowbreak{}trees} \\
Lemma~\ref{lem:jaeger}: Jaeger's Parity-Forest Theorem~\cite{jaeger1979} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}jaeger\_\allowbreak{}supereulerian\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}spanning\_\allowbreak{}trees} \\
Theorem~\ref{thm:clique-vt4}: Unconditional $d\ge 4$ VT Clique-Replacement Healing & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}vt\_\allowbreak{}deg\_\allowbreak{}ge\_\allowbreak{}four\_\allowbreak{}clique\penalty5000{}Replacement\_\allowbreak{}hamiltonian} \\
Proposition~\ref{prop:clique-aut}: Automorphism Rigidity of Clique Replacement; cf.~\cite{alspachdobson2015} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}clique\penalty5000{}Replacement\_\allowbreak{}aut\_\allowbreak{}equiv} \\
Proposition~\ref{prop:clique-vt-at}: Vertex-Transitivity Scope of Clique Replacement; cf.~\cite{alspachdobson2015} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}clique\penalty5000{}Replacement\_\allowbreak{}is\penalty5000{}Vertex\penalty5000{}Transitive\_\allowbreak{}iff\_\allowbreak{}is\penalty5000{}Arc\penalty5000{}Transitive} \\
Proposition~\ref{prop:witness-b14}: Bridged $5$-Regular Sharpness Witness $B_{14}^{(5)}$ & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}b14\_\allowbreak{}bridged\_\allowbreak{}not\_\allowbreak{}hamiltonian} \\
Proposition~\ref{prop:witness-g17}: Even Healing Contrast Witness $G_{17}^{(4)}$; cf.~\cite{chvatal1973} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}g17\_\allowbreak{}nonhamiltonian\_\allowbreak{}heals\_\allowbreak{}under\_\allowbreak{}clique\penalty5000{}Replacement} \\
Proposition~\ref{prop:witness-g26}: Odd Non-Traceable Healing Witness $G_{26}^{(5)}$; cf.~\cite{chvatal1973} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}g26\_\allowbreak{}nontraceable\_\allowbreak{}heals\_\allowbreak{}under\_\allowbreak{}clique\penalty5000{}Replacement} \\
Lemma~\ref{lem:s5-no-10}: No Order-$10$ Regular Subgroup in $S_5$ on Pairs & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}s5\_\allowbreak{}no\_\allowbreak{}regular\_\allowbreak{}subgroup\_\allowbreak{}order\_\allowbreak{}10} \\
Lemma~\ref{lem:s5-no-30}: No Subgroup of Order $30$ in $S_5$ & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}s5\_\allowbreak{}no\_\allowbreak{}subgroup\_\allowbreak{}order\_\allowbreak{}30} \\
Lemma~\ref{lem:g336-no-28-84}: Sylow-$7$ Obstruction in Order-$336$ Groups & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}group336\_\allowbreak{}no\_\allowbreak{}subgroup\_\allowbreak{}order\_\allowbreak{}28\_\allowbreak{}or\_\allowbreak{}84} \\
Theorem~\ref{thm:sporadics-noncayley}: Non-Cayleyness of All Four Nontrivial Sporadic VT Graphs; cf.~\cite{alspachdobson2015} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}sporadics\_\allowbreak{}not\_\allowbreak{}cayley} \\
Lemma~\ref{lem:gp-iso}: Alspach Parameter Isomorphism & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}gen\penalty5000{}Petersen\_\allowbreak{}alspach\_\allowbreak{}iso\_\allowbreak{}exists} \\
Theorem~\ref{thm:gp-collision}: Generalized Petersen Arithmetic Collision & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}gp\_\allowbreak{}fgw\_\allowbreak{}alspach\_\allowbreak{}arithmetic\_\allowbreak{}collision} \\
Theorem~\ref{thm:lp-hamconn}: Hamilton-Connectedness of $L(P_{10})$; cf.~\cite{dupuiswagon2015} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}line\penalty5000{}Petersen\_\allowbreak{}hamilton\_\allowbreak{}connected} \\
Theorem~\ref{thm:lp-160}: Exact Hamiltonian Cycle Multiplicity of $L(P_{10})$; cf.~\cite{weisstein_plg} & Lean kernel & \texttt{Lovasz\penalty5000{}VT.\allowbreak{}line\penalty5000{}Petersen\_\allowbreak{}undirected\_\allowbreak{}ham\penalty5000{}Cycle\_\allowbreak{}card\_\allowbreak{}eq\_\allowbreak{}160} \\*
Proposition~\ref{prop:census}: Exhaustive $1\le n\le 15$ Vertex-Transitive Census; cf.~\cite{dupuiswagon2015}; External Certificate & Cert-only & External certificate: compute.\allowbreak{}py (b\penalty5000{}594320ff\penalty5000{}3f\penalty5000{}3) [regenerable; not replayed] \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}